\pdfoutput=1

\documentclass[11pt,letterpaper]{article}
\usepackage{researchpreprint}
\RequirePackage{amsmath,amssymb,graphicx,booktabs,microtype,xcolor}
\newcommand{\preprinttitle}[3]{%
  \begingroup\centering
  {\LARGE\rmfamily\bfseries\color{ResearchInk}#1\par}
  \vspace{6pt}{\large #2\par}
  \vspace{2pt}{\small #3\par}
  \vspace{6pt}
  \endgroup}
\usepackage{mathtools,amsthm,array,tabularx}
\hypersetup{
  pdftitle={Wire Lower Bounds for Depth-Three Real Threshold Circuits and Depth-Four Majority Circuits},
  pdfauthor={Zachary A. Hampton and Bilal Khan}
}

\newcommand{\idunderscore}{\textunderscore\penalty0\hskip0pt\relax}
\DeclareRobustCommand{\id}[1]{{\ttfamily\let\_\idunderscore #1}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\Pr}
\newcommand{\Bit}{\mathbb{F}_2}
\newcommand{\THR}{\mathrm{THR}}
\newcommand{\MAJ}{\mathrm{MAJ}}

\newcommand{\TC}{\mathsf{TC}^0}
\newcommand{\classP}{\mathsf{P}}
\newcommand{\classENP}{\mathsf{E}^{\mathsf{NP}}}
\newcommand{\sgn}{\operatorname{sign}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\orient}{\operatorname{orient}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\uses}{\operatorname{uses}}
\newcommand{\wires}{\operatorname{wires}}
\newcommand{\mass}{\operatorname{mass}}
\newcommand{\score}{\operatorname{score}}
\newcommand{\bias}{\operatorname{bias}}
\newcommand{\charge}{\operatorname{charge}}
\newcommand{\price}{\operatorname{price}}
\newcommand{\lost}{\operatorname{lost}}
\newcommand{\activeG}{\operatorname{active}}
\newcommand{\tally}{\operatorname{tally}}
\newcommand{\book}{\operatorname{book}}
\newcommand{\chart}{\operatorname{chart}}
\newcommand{\face}{\mathcal{F}}
\newcommand{\Grid}{\mathcal{G}}
\newcommand{\polylog}{\operatorname{polylog}}

\begin{document}

\preprinttitle{Wire Lower Bounds for Depth-Three Real Threshold\\
Circuits and Depth-Four Majority Circuits}
  {Zachary A. Hampton and Bilal Khan}
  {School of Computer Science and Engineering, California State University, San Bernardino\\
   \{Zachary.Hampton, Bilal.Khan\}@csusb.edu}

\begin{abstract}
We prove an unconditional wire lower bound for one explicit Boolean function family $F = \{F_n\} \in \mathsf{P}$.
For every $n \ge 784 \cdot 2^{107}$, no shared real-weight threshold circuit of depth at most three ($\mathrm{THR}^3$) with $w \le 2^{-48} n^{5/3}/L^{4/3}$ physical wires computes $F_n$ exactly, even with a free integer threshold vote of $\ell_1$-mass at most $n^2$ over all inputs and gates.
Here $L = \lfloor \log_2 n \rfloor$.
We allow unbounded fan-out and arbitrary skip connections.
Counting the top wires, the same lower bound holds for $\mathrm{MAJ} \circ \mathrm{THR}^3$, including $\mathrm{MAJ}^4$.
Combining the ScaleShift gate estimate with our counting argument gives the same power $n^{5/3}$ with a denominator of $\log^6 n$.
Our coupled lattice restriction improves it to $L^{4/3}$.
The same $F$ also resists approximation on uniform inputs.
For every fixed $0 < \varepsilon \le 1/2$ and all sufficiently large $n$, any single $\mathrm{THR}^3$ output $g$ with $w \le \varepsilon 2^{-44} n^{3/2}/L^2$ satisfies $|\Pr[g=F_n]-1/2| < \varepsilon$.
This average-case bound does not cover votes.
We claim no lower bound for unrestricted depth-four real threshold circuits.
We prove neither $\mathsf{P} \not\subseteq \mathsf{TC}^0$ nor $\mathsf{P} \ne \mathsf{NP}$.
Lean 4 checks the exact bounds in the layer model, one-sided uniform agreement, evaluator correctness, and a polynomial loop count.
Three prose arguments cover general circuit representation, multitape bit costs, and output complementation for the two-sided bound.
This work relied extensively on AI assistance under human direction.
\end{abstract}

% =============================================================================
\section{Introduction}
\label{sec:intro}
% =============================================================================

Our main result concerns a free integer vote over a shared real threshold circuit of depth at most three.
We prove unconditionally that there is one explicit family $F=\{F_n\}\in\classP$ such that, for every $n\ge 784\cdot 2^{107}$, exact computation of $F_n$ requires
\[
  w > \frac{2^{-48} n^{5/3}}{\lfloor\log_2 n\rfloor^{4/3}}
\]
physical wires in the real threshold layers, even if the final vote can read every input and gate with total absolute weight at most $n^2$.
The three layers may share gates, use arbitrary real weights, and skip layers.
A unit vote selects any one node.
A majority vote has mass equal to its fan-in, so the same bound on \emph{total} wires covers $\MAJ\circ\THR^3$ and hence $\MAJ^4$.

The logarithmic denominator depends on how we restrict the inputs.
Combining the ScaleShift survival estimate of \citet[Theorem~4.1]{ZL26} with our counting argument gives the same power $n^{5/3}$ with a $\log^6 n$ denominator (Section~\ref{sec:related}).
We couple the choice of live inputs to integer shifts of the bottom gates.
With all other random choices fixed, each bottom gate has at most one shift at which it remains nonconstant.
This reduces the denominator exponent from $6$ to $4/3$ without first removing the most frequently read inputs.

For the same $F$, fix any $0<\varepsilon\le 1/2$. At every sufficiently large $n$, a single $\THR^3$ output needs more than $\varepsilon 2^{-44} n^{3/2}/\lfloor\log_2 n\rfloor^2$ wires to achieve uniform advantage at least $\varepsilon$.
The starting length here depends on $\varepsilon$.
We give no average-case bound for votes and no lower bound for unrestricted real depth four or higher.
We claim neither $\classP\not\subseteq\TC$ nor $\classP\ne\mathsf{NP}$.

\subsection{Circuit Models and Main Results}
\label{sec:results}

A \emph{real threshold gate} over a finite set of available nodes $I$ specifies a nonnegative integer multiplicity $\uses(i) \in \N$, a real weight $\mathrm{weight}(i) \in \R$ for each $i \in I$, and a real cutoff $t \in \R$.
Its effective coefficient is $c_i = 0$ if $\uses(i) = 0$ and $c_i = \mathrm{weight}(i)$ otherwise, with no integrality, precision, magnitude, or common-denominator restriction on $c_i$ or $t$.
On $x \in \{0,1\}^I$ the gate computes $\ind[\sum_{i \in I} c_i x_i \ge t] \in \{0,1\}$, at physical wire cost $\sum_{i \in I} \uses(i)$.
A \emph{layer} of arbitrary finite width appends fresh gates to the node pool while retaining all earlier nodes for free, allowing unbounded fan-out and arbitrary raw or intermediate skip edges; every physical incoming incidence into a gate is charged.
A \emph{shared depth-at-most-three real threshold circuit} ($\THR^3$) consists of three successive layers $B, M, T$ built on the $n$ input nodes, with total physical wire count $w = w_B + w_M + w_T$.
Remark~\ref{rem:representation} proves in prose that this model captures every acyclic depth-at-most-three real threshold DAG with arbitrary parallel edges, negations, constants, strict inequalities, and skips without path padding or formula expansion.

An \emph{integer vote} $v$ on available nodes $J$ has integer weights $a_j \in \Z$ and integer cutoff $\theta \in \Z$, computes $\ind[\sum_{j \in J} a_j z_j \ge \theta]$, and has $\ell_1$-mass $\mass(v) = \sum_{j \in J} |a_j|$.
An \emph{unweighted majority} $\MAJ(\uses)$ with multiplicities $\uses : J \to \N$ is the special case $a_j = \uses(j)$ and $\theta = \lfloor (r+1)/2 \rfloor = \lceil r/2 \rceil$, where $r = \sum_{j \in J} \uses(j)$ is the physical top fan-in.
Placing an unweighted majority gate over the nodes of a shared three-layer real threshold circuit yields $\MAJ \circ \THR^3$, which contains all shared depth-at-most-four majority circuits ($\MAJ^4$).

Throughout the paper we write
\[
  L = \lfloor \log_2 n \rfloor, \qquad
  C(n) = \frac{n^{5/3}}{2^{48} L^{4/3}}, \qquad
  U(n) = \frac{n^{3/2}}{2^{44} L^{2}}, \qquad
  N_0 = 2^{23} \cdot 28^2 \cdot 2^{84} = 784 \cdot 2^{107}.
\]
Both caps exceed $1$ well below $N_0$: integer tests give $C(n) \ge 1$ starting at $n = 7{,}477{,}972{,}398$ ($L = 32$) and $U(n) \ge 1$ starting at $n = 80{,}405{,}027{,}937$ ($L = 36$), while at $N_0 \approx 1.27 \times 10^{35}$ we have $C(N_0) \approx 2.02 \times 10^{41}$ and $U(N_0) \approx 1.92 \times 10^{35}$.
Here ``exact computation'' means correctness on every input $z \in \{0,1\}^n$ (not exact-threshold $\mathrm{ETHR}$ gates~\citep{HP10}).

\begin{theorem}[Free integer vote over shared $\THR^3$]
\label{thm:main}
There is an explicit Boolean function family $F = \{F_n\}_{n \ge 0}$ in deterministic polynomial time ($\classP$) with the following property.
For every $n \ge N_0$, let $(B,M,T)$ be any shared real threshold circuit of depth at most three on $\{0,1\}^n$ with $w=w_B+w_M+w_T\le C(n)$ physical wires.
\begin{enumerate}
  \item[(a)] Every integer vote $v$ on the available nodes with $\mass(v)\le n^2$ satisfies $v(\mathrm{out}(z))\ne F_n(z)$ for some $z\in\{0,1\}^n$. The wires of $v$ are free.
  \item[(b)] In particular, no single node $j$ (raw input or gate in $B$, $M$, or $T$) computes $F_n$ on all of $\{0,1\}^n$.
\end{enumerate}
\end{theorem}

\begin{corollary}[Charged $\MAJ \circ \THR^3$ and $\MAJ^4$]
\label{cor:maj4}
For the same explicit family $F \in \classP$ and every $n \ge N_0$, any shared depth-at-most-three real threshold circuit $(B, M, T)$ followed by an unweighted majority gate $\MAJ(\uses)$ over all available nodes that computes $F_n$ exactly must satisfy
\[
  w_B + w_M + w_T + \sum_j \uses(j) \;>\; C(n).
\]
In particular, every shared depth-at-most-four majority circuit ($\MAJ^4$) computing $F_n$ requires strictly more than $C(n)$ total physical wires.
\end{corollary}

As explained in Remark~\ref{rem:representation}, signed, strict, and complemented-literal majority variants all reduce to Theorem~\ref{thm:main}(a) because their integer $\ell_1$-mass is at most their physical top fan-in, which lies below $n^2$ whenever total wires are at most $C(n)$.
Allowing the family to scale with a fixed exponent handles arbitrary fixed polynomial vote masses.

\begin{corollary}[Arbitrary fixed polynomial vote mass]
\label{cor:polyvote}
For every fixed natural number $A \in \N$, there exists an explicit Boolean function family $F^{(A)} = \{F^{(A)}_n\}_{n \ge 0}$ in $\classP$ (depending on $A$) and an explicit threshold $N_A = (A+1)^2 \cdot 2^{23}(28+A)^2 2^{3(28+A)}$ such that for every $n \ge N_A$, no shared depth-at-most-three real threshold circuit with $w \le C(n)/(A+1)^2$ wires, augmented by a free integer vote of $\ell_1$-mass at most $n^A$, computes $F^{(A)}_n$ exactly.
\end{corollary}

For the \emph{same} explicit family $F \in \classP$ of Theorem~\ref{thm:main}, we prove a full-uniform average-case lower bound on $\{0,1\}^n$ (including all padding coordinates) for single depth-at-most-three real threshold outputs.

\begin{theorem}[Full-uniform average-case lower bound for $\THR^3$]
\label{thm:uniform}
Let $F = \{F_n\}_{n \ge 0} \in \classP$ be the explicit family of Theorem~\ref{thm:main}.
\begin{enumerate}
  \item[(a)] \emph{(Explicit finite bound; direct parameter substitution into \id{Fair.uniform\_finite}.)} For every $n \ge N_0$ with block index $k = \mathrm{index}(n)$ (Section~\ref{sec:target}), every shared depth-at-most-three real threshold circuit $(B, M, T)$ satisfying $n + w_B + w_M + w_T \le k^2 2^{5k}$, and every node $j$ of the circuit,
  \[
    2 \Prb_{z \sim \{0,1\}^n}\!\big[F_n(z) = \mathrm{out}_j(z)\big] - 1
    \;\le\; \frac{2}{n} + \frac{n + w_B + w_M}{2k\, 2^{9k/2}}.
  \]
  \item[(b)] \emph{(Fixed-advantage asymptotic form.)} For every fixed $0 < \varepsilon \le 1$, there exists a starting length $N(\varepsilon)$ such that for every $n \ge N(\varepsilon)$, every shared depth-at-most-three real threshold circuit $(B, M, T)$ with total physical wire count $w \le \varepsilon U(n)$, and every output node $j$,
  \[
    \Prb_{z \sim \{0,1\}^n}\!\big[F_n(z) = \mathrm{out}_j(z)\big] \;<\; \frac{1}{2} + \varepsilon.
  \]
\end{enumerate}
\end{theorem}

The Lean export \id{uniform\_thr3\_lower\_bound} asserts existence of $N(\varepsilon)$; its proof yields the explicit value $N(\varepsilon) = \max\{N_0, b(\lfloor 2^{30}/\varepsilon \rfloor + 1)\}$.
For $\varepsilon > 1/2$, part~(b) is automatic; the substantive regime is $0 < \varepsilon \le 1/2$.
Because Lean exports the one-sided agreement inequality in Theorem~\ref{thm:uniform}(b), we record the two-sided consequence as a short external corollary (proved in Section~\ref{sec:uniform-proofs}).

\begin{corollary}[Two-sided uniform advantage; external deduction]
\label{cor:twosided}
Under the hypotheses of Theorem~\ref{thm:uniform}(b) with $0 < \varepsilon \le 1/2$ and $n \ge N(\varepsilon)$, every output node $j$ of a shared depth-at-most-three real threshold circuit with $w \le \varepsilon U(n)$ satisfies
\[
  \Big|\Prb_{z \sim \{0,1\}^n}\!\big[F_n(z) = \mathrm{out}_j(z)\big] - \frac{1}{2}\Big| \;<\; \varepsilon.
\]
Consequently, any circuit family with $w(n) = o(U(n))$ wires has vanishing uniform advantage against $F_n$.
\end{corollary}

\paragraph{Verification and AI assistance.}
The authors directed extensive AI assistance in proof discovery, parameter selection, formalization, and writing.
The 34 modules in the Lean~4 library check the bounds in the layer model, the one-sided uniform inequality, evaluator correctness, and a polynomial bound on the loop schedule (Section~\ref{sec:lean}).
Three short arguments are in prose.
Remark~\ref{rem:representation} represents general acyclic circuits in the layer model without adding wires.
Theorem~\ref{thm:tm-bitcost} bounds the bit cost on a multitape Turing machine.
Corollary~\ref{cor:twosided} complements the output to obtain the two-sided uniform bound.

\subsection{Comparison with Prior Work}
\label{sec:related}

We compare nonuniform circuits by the number of physical incoming wires, including parallel occurrences.
The depth includes the output gate.
Merging parallel wires can only reduce the count, so lower bounds for merged circuits also apply to physical incidences.
Conversely, our real layers allow one wire per nonzero coefficient.
At fixed depth $d$, inserting identity gates along skip wires increases the wire count by at most a factor of $d$ when a comparison requires consecutive layers.
Polynomial-size simulations that add a majority layer~\citep{GHR92} need not preserve wire exponents.
The inclusion $\MAJ^4\subseteq\MAJ\circ\THR^3\subseteq\THR^4$ preserves the wire count in the direction shown.

\begin{table}[t]
\centering
\caption{Exact computation for explicit families in $\classP$. The free vote row counts only the three real layers and allows integer mass up to $n^2$. All other rows count total wires. The two $\THR^4$ parity bounds also apply to $\MAJ\circ\THR^3$ and $\MAJ^4$ by inclusion.}
\label{tab:exact-comparison}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\textwidth}{@{}l l l >{\raggedright\arraybackslash}X@{}}
\toprule
Circuit & Family & Wire lower bound & Source and status \\
\midrule
$\MAJ\circ\THR^2$ & Coded $B_n$ & $\Omega(n^{5/2}/\log^{7/2} n)$ & \citet[Thm.~1.3]{KW16} \\
\midrule
$\THR^3$ & Parity & $\Omega(n^{7/6})$ & \citet[Cor.~4]{IPS97} \\
$\THR^3$ & Parity & $\Omega(n^{61/48}/\log^{15/2} n)$ & \citet[v3, Thm.~5.1, Table~2]{ZL26} \\
$\THR^3$ & Parity & $\Omega(n^{4/3}/\log^{16/3} n)$ & Derived below from \citet{ZL26} and \citet{WZ26} \\
$\THR^4$ & Parity & $\Omega(n^{17/16})$ & \citet[Cor.~4]{IPS97} \\
$\THR^4$ & Parity & $\Omega(n^{19/17}/\log^{15/2} n)$ & \citet[v3, Thm.~5.1, Table~2]{ZL26} \\
\midrule
$\THR^3$ + free vote & Coded $F_n$ & $> 2^{-48}n^{5/3}/L^{4/3}$ & Theorem~\ref{thm:main}(a) \\
$\THR^3$ & Coded $F_n$ & $> 2^{-48}n^{5/3}/L^{4/3}$ & Theorem~\ref{thm:main}(b) \\
$\MAJ\circ\THR^3$, $\MAJ^4$ & Coded $F_n$ & $> 2^{-48}n^{5/3}/L^{4/3}$ & Corollary~\ref{cor:maj4} \\
$\THR^4$ & Coded $F_n$ & No result here & Unrestricted real output \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[t]
\centering
\caption{Agreement on the uniform cube. A fixed advantage $\varepsilon$ means agreement at least $1/2+\varepsilon$. Earlier correlation bounds give stronger error decay in their respective wire ranges. Only the last row concerns our family.}
\label{tab:uniform-comparison}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{}l >{\raggedright\arraybackslash}p{.33\textwidth} >{\raggedright\arraybackslash}X@{}}
\toprule
Circuit & Family and source & Guarantee \\
\midrule
$\THR^2$ & Andreev $A_n$, \citet[Thm.~1.1]{KW16} & Fixed advantage requires $\Omega(\varepsilon^3 n^{5/2}/\log^{7/2} n)$ wires. \\
$\THR^3$ & Parity, \citet[Thm.~1]{YXie26Parity} & Fixed error in $(0,1/2)$ requires $\Omega(n^{7/6}/\log^{1/3} n)$ wires. \\
$\THR^3$ & Depth-four read-once tree, \citet{HHTT23} & Agreement $\le 1/2+n^{-2^{-30}}$ for $w\le n^{1+2^{-30}}$. \\
$\THR^4$ & Parity, \citet[Thm.~1]{YXie26Parity} & Fixed error in $(0,1/2)$ requires $\Omega(n^{17/16}/\log^{7/16} n)$ wires. \\
$\THR^4$ & Depth-five read-once tree, \citet{HHTT23} & Agreement $\le 1/2+n^{-2^{-40}}$ for $w\le n^{1+2^{-40}}$. \\
\midrule
$\THR^3$ & Coded $F_n$, Theorem~\ref{thm:uniform}(b) & Agreement $<1/2+\varepsilon$ for $w\le\varepsilon 2^{-44} n^{3/2}/L^2$, fixed $0<\varepsilon\le 1/2$, and $n\ge N(\varepsilon)$. \\
\bottomrule
\end{tabularx}
\end{table}

The witness matters in Table~\ref{tab:exact-comparison}.
Parity has a depth-three $O(n^{3/2})$ upper bound~\citep[Table~2 and Appendix~F]{ZL26}, so it cannot witness our $n^{5/3}/L^{4/3}$ lower bound.
The uniform depth-four rows in Table~\ref{tab:uniform-comparison} apply to $\MAJ\circ\THR^3$ by inclusion.
For generalized Andreev, \citet{CSS18} obtain stretched-exponentially small advantage at $n^{1+2^{-\Theta(d)}}$ wires.
See also \citet{KKL17} for polynomial threshold circuits.

\paragraph{How the parity comparison is derived.}
The $4/3$ parity row is our deduction from two preprints. It appears neither in ScaleShift v3 nor in the Lean development.
Write $K=w/n$ for a depth-three parity circuit.
Every input must be read, and $K>n^{1/3}$ already suffices, so assume $1\le K\le n^{1/3}$.
Apply \citet[Theorem~4.1 and Lemma~C.2]{ZL26} with $D\le 10K$ and $p=c/(K^{3/2}\log^8 n)$ for a sufficiently small absolute $c>0$.
Then $pn\gg\log n$, $p\le 1/(80\ln n)$ for large $n$, and the deletion term is $O(nK^{3/2}p^2\log^8 n)=O(cpn)$.
The remaining depth-two circuit computes parity or its complement on $m\ge 0.3pn$ variables with $O(nK^{3/2}p\log^7 n)$ bottom wires.
By \citet[Lemma~C.1]{ZL26}, it needs at least $m S(m-1)/2$ such wires, where $S(t)$ is the minimum number of hyperplanes required to slice every edge of the $t$-cube.
The bound $S(t)=\Omega(t/\log t)$ of \citet[Theorem~1.1]{WZ26} gives
\[
  (pn)^2/\log n=O(nK^{3/2}p\log^7 n),
  \quad n=O(K^3\log^{16} n),
  \quad w=\Omega(n^{4/3}/\log^{16/3} n).
\]
For earlier slicing bounds see \citet{SX25} and \citet{Xie26}.

\paragraph{What the restriction estimates give for the coded family.}
We distinguish results stated in the literature and preprints checked through December~17, 2026 from estimates obtained by combining their lemmas with our counting step.

\begin{itemize}
  \item \textbf{Two real layers.}
  \citet[Theorem~1.1]{KW16} bound uniform agreement with Andreev's $A_n$ for two real layers.
  Their Theorem~1.3 concerns exact computation of a different, coded $B_n$ by a majority over two real layers.
  Our majority corollary allows a third shared real layer below the majority.
  \citet{Reitwiessner26} obtains $\Omega(n^{5/2}/\log^{5/2} n)$ wires and $\Omega(n^{3/2}/\log^2 n)$ gates for depth-two Andreev in the worst case.
  Earlier results include \citet{HG91} for monotone circuits or bounded bottom fan-in and \citet{PS94} for depth-two parity with polynomial integer weights.

  \item \textbf{Uniform inputs.}
  \citet[Lemma~1.1]{KW16} show that leaving one uniform coordinate live in each of $g$ equal blocks of total size $m$ leaves a fixed threshold gate nonconstant with probability $O(g/\sqrt m)$.
  Condition on the data and padding, take $g=2s=\Theta(\log n)$ and $m=\Theta(n)$, and sum against our incoming and outgoing wire charges.
  The expected charge is $O((n+w)\log n/\sqrt n)$.
  Dividing by the counting budget $\Theta(n/\log n)$ and using our uniform completion and packing argument recovers the $n^{3/2}/\log^2 n$ scale.
  Section~\ref{sec:uniform} proves the needed estimate directly from the second moment $(1+1/h)^{2s}$.

  \item \textbf{Exact computation.}
  The following comparison uses \citet[Theorem~4.1]{ZL26} with our coded family and counting argument.
  Fix the data and padding, then fix a small constant fraction $\eta$ of the most frequently read address positions.
  The maximum remaining read degree is $D=O(1+w/n)$, and at most $4\eta s$ groups lose more than half their positions.
  With survival rate $p=C_0\log n/n$, the other groups contribute at most $2s\exp(-ph/2)$ expected misses.
  Since $2s=256k$ and $h=\Theta(n/\log n)$, we can choose $\eta$ small and $C_0$ large to keep the expected misses below $k/4$.
  A gate with at least two inputs survives with probability $O(\log^7 n\sqrt D\,p)$, and a unary gate survives with probability at most $p$.
  Summing against our wire charges gives $O(((n+w)/n)^{3/2}\log^8 n)$. For a sufficiently small constant $c$, this fits $E/4=\Theta(n/\log n)$ when $w\le c n^{5/3}/\log^6 n$.
  This calculation explains the $\log^6 n$ comparison in the introduction.
  Our lattice restriction avoids this pruning step and reduces the logarithmic exponent by $14/3$.

  \item \textbf{Algebraic, voting, counting, and formalization context.}
  Our target uses the powering small-bias generator of \citet[Section~5, Construction~3]{AGHP92}.
  Our voting lemma adapts the discriminator lemma of \citet[Section~3]{HMPST93} to signed integer weights, arbitrary cutoffs, a constant child, and any common nonnegative measure (cf.\ the signed-integer face discriminator lemma in \texttt{Discriminator.lean} of \citet{CSLibFrontier}).
  \citet[Theorem~1(1)]{Maass97} uses fixed-gate cut counting by acceptance rank to obtain an $\Omega(n/\log n)$ gate bound for coincidence detection (cf.\ linear gate bounds~\citep{GT93,ROS94a,VRPS21} and universal threshold counting over fixed features~\citep{ROS94b}); our dictionary extends fixed-gate cut counting across two shared layers via outgoing-multiplicity charging without bounding width or fan-out.
  Algorithmic $\classENP$ bounds~\citep{ACW16,Tamaki16,CTW26,Nag26}, quantified derandomization of sparse threshold circuits~\citep{Tell18}, bootstrapping~\citep{CT19}, and the PRG of \citet{HHTT21} address different witness classes, promises, or depths.
  In Lean~4, \citet{CSLibFrontier} already formalizes real-weight threshold wire lower bounds at arbitrary fixed depth (including \citet{Hoerner26IPS} for the IPS parity bounds at depths three, four, and general~$d$), depth-two Andreev and coded-function bounds with an uncharged top majority over two shared real layers~\citep{Reitwiessner26B}, signed-weight face discrimination, powering small-bias masks, and parity upper-bound schedules; partial formalizations of depth-two $\classENP$ bounds also appear in revisions of \citet{Nag26}.
  Our Lean~4 development formalizes the depth-three $n^{5/3}/L^{4/3}$, $\MAJ \circ \THR^3$, and uniform $n^{3/2}/L^2$ bounds by tracking variation through a second shared real layer under incoming-plus-outgoing wire charging.
\end{itemize}

\subsection{Proof Overview}
\label{sec:overview}

The target $F_n$ divides the active prefix of $n$ bits into $2s$ address parity groups of size $h$ and $m$ data bits $x \in \Bit^m$ (ignoring $r = n - 2sh - m$ padding bits).
Writing $\omega = (u, v) \in \Bit^s \times \Bit^s$ for the $2s$ group parities and identifying $u$ with an element of $\F_{2^s} \cong \Bit[X]/(\mu_s)$ (for the lexicographically first monic irreducible $\mu_s$ of degree $s$), we define $F_n(y, x, \zeta) = \langle v,\, \mathrm{bits}(\sum_{i=0}^{m-1} x_i u^i)\rangle_{\Bit}$.
At the main block scale $k = \Theta(\log n)$, we take $s = 128k$, $h = 2^{14} k 2^{3k}$, $m = 2^{22} k^2 2^{3k}$, so $n \asymp k^2 2^{3k}$, and wire budget $W = k^2 2^{5k} \asymp n^{5/3}/\log^{4/3} n$.

\paragraph{Worst-case proof (Sections~\ref{sec:restriction}--\ref{sec:worstcase}).}
Fix a shared circuit $(B, M, T)$ and vote $v$ of mass $\le S$ allegedly computing $F_n$.
First, virtually augment $B$ with $n$ unit-cost identity copies of the raw inputs (raising the bottom wire sum to $n + w_B$, absorbed into $W$) and charge each bottom node $g$ its incoming wires \emph{plus} full outgoing multiplicity into $M$: $\price(g) = \wires(\widetilde{B}_g) + \sum_\ell \uses(M_\ell, g)$, summing to $n + w_B + w_M \le W$.
Second, for each fixed message $x \in \Bit^m$ (with spare bits set to $0$), draw independent uniform integer gate shifts $\sigma_g \in \{-L_0, \dots, L_0\}$ and position coins $\tau_i \in \{-H, \dots, H\}$.
Position $i$ is live iff $\tau_i = \bias(\sigma, i) = \sum_g \orient(c_{g,i})\,\sigma_g$, and otherwise fixed to $\ind[\tau_i < \bias(\sigma, i)]$.
Increasing $\sigma_g$ pushes every positively weighted coordinate of $\widetilde{B}_g$ weakly up and negatively weighted coordinate weakly down, so $\widetilde{B}_g$ can be active at \emph{at most one} shift $\sigma_g$, giving survival probability $\le 1/(2L_0+1)$ independent of read degree.
Saturation ($|\bias(\sigma, i)| > H$) is paid solely in the expected number of missed parity groups via $\E_\sigma[\bias(\sigma, i)^2] \le L_0^2 \sum_g \uses(\widetilde{B}_g, i)$.
Minimizing $E \cdot |\lost| + q \cdot \charge$ gives one mask $\rho_x$ with $\le q = k$ missed groups and active bottom price $\le E = 4k 2^{3k}$.

Third, choosing one live representative per hit group yields a \emph{chart} (out of $(2(h+1))^{2s}$ choices) and an affine face $\face_x \subseteq \Bit^{2s}$ of size $\ge 2^{2s-q}$ realizing all addresses $\omega \in \face_x$.
Since every varying middle gate reads at least one varying bottom node with positive multiplicity, $\charge(\rho_x) \le E$ caps both the number of varying bottom rows and the number of varying middle rows at $E$.
Because $(B, M, T)$ is fixed before $x$ varies, equal charts and equal books of varying nodes with their acceptance counts (tallies) over $\Bit^{2s}$ preserve pairwise score differences at every fixed gate; nestedness of cuts then forces identical outputs on $B$ and $M$, and one final label plus tally uniquely determines the discriminator child $j_x$ on $\Bit^{2s}$.
The key count is at most $(2(h+1))^{2s}((W+1)(2^{2s}+1))^{2E+1} = 2^{O(k^2 2^{3k})}$.
Fourth, the signed-mass discriminator lemma gives correlation $\ge 1/(2S+1)$ between $F_x$ and child $j_x$ on $\face_x$; face-supported Gram packing against the AGHP code bounds every key fiber by $2 \cdot 2^q (2S+1)^2$, giving strictly fewer than $2^m$ messages---a contradiction.

\paragraph{Uniform average-case proof (Section~\ref{sec:uniform}).}
For every fixed assignment to the spare bits, we sample a \emph{fair} mask selecting one uniform live coordinate $r(\kappa) \in [h]$ per group $\kappa \in [2s]$ and setting all remaining coordinates uniformly.
Re-randomizing the $2s$ live coordinates restores the exact uniform distribution on $\{0,1\}^{2sh}$.
Sandwiching each gate's activity indicator between forcing the $2s$ live bits to its maximizing vs.\ minimizing orientations and bounding the mixture density's second moment by $(1+1/h)^{2s} \le 1 + \delta^2$ ($\delta = 2^{-3k/2}$) yields per-gate survival $\le 2\delta$ and expected charge $\le 2\delta(n + w_B + w_M)$.
Holding the fair mask fixed, an unconditioned packing average over all $2^m$ messages bounds correlation by $2/n + \E_x[\mathrm{cost}(x)]/E$, and transposing expectations completes the proof.

% =============================================================================
\section{Models, Target Family, and Explicit \texorpdfstring{$\classP$}{P} Membership}
\label{sec:models}
% =============================================================================

We write $\Bit = \Z/2\Z = \{0,1\}$, $\val : \Bit \to \{0,1\} \subset \R$ for $\val(0) = 0$, $\val(1) = 1$, and $\sgn : \Bit \to \{-1,+1\} \subset \R$ for $\sgn(0) = -1$, $\sgn(1) = +1$.
For a proposition $P$, $\mathrm{test}(P) \in \Bit$ equals $1$ if $P$ holds and $0$ otherwise, and $\ind[P] = \val(\mathrm{test}(P)) \in \{0,1\} \subset \R$.

\subsection{Circuit and Vote Models}

Following \id{Models.lean}, a \emph{real threshold gate} $g$ on finite input pool $I$ is a triple $(\uses_g, \mathrm{weight}_g, t_g)$ with $\uses_g : I \to \N$, $\mathrm{weight}_g : I \to \R$, and $t_g \in \R$.
Its effective coefficients, physical wire count, affine score, and Boolean output on $x \in \Bit^I$ are
\[
  c_g(i) = \begin{cases} 0 & \text{if } \uses_g(i) = 0, \\ \mathrm{weight}_g(i) & \text{if } \uses_g(i) > 0, \end{cases}
  \qquad
  \wires(g) = \sum_{i \in I} \uses_g(i),
\]
\[
  \score_g(x) = \sum_{i \in I} c_g(i)\,\val(x_i),
  \qquad
  g(x) = \mathrm{test}\big(t_g \le \score_g(x)\big).
\]
A \emph{copy gate} $\mathrm{copy}_j$ sets $\uses(i) = \ind[i=j]$, $\mathrm{weight}(i) = 1$, and $t = 1$, so $\wires(\mathrm{copy}_j) = 1$ and $\mathrm{copy}_j(x) = x_j$.
A \emph{layer} $L$ on input pool $I$ consists of a width $W_L \in \N$ and gates $(L_j)_{j \in [W_L]}$ over $I$; its node pool is $\mathrm{Nodes}(L) = I \sqcup [W_L]$, its wire count is $\wires(L) = \sum_{j \in [W_L]} \wires(L_j)$, and $L.\mathrm{run} : \Bit^I \to \Bit^{\mathrm{Nodes}(L)}$ preserves $x$ on $I$ and writes $L_j(x)$ on $[W_L]$.
Three layers $B$ on $I$, $M$ on $\mathrm{Nodes}(B)$, and $T$ on $\mathrm{Nodes}(M)$ form a shared depth-at-most-three real threshold circuit with output vector $\mathrm{out}(z) = T.\mathrm{run}(M.\mathrm{run}(B.\mathrm{run}(z))) \in \Bit^{\mathrm{Nodes}(T)}$ and total physical wire count $w = \wires(B) + \wires(M) + \wires(T)$.

An \emph{integer vote} $v = (a, \theta)$ on finite pool $J$ has weights $a : J \to \Z$ and cutoff $\theta \in \Z$, with
\[
  \mass(v) = \sum_{j \in J} |a_j|,
  \qquad
  \score_v(z) = \sum_{j \in J} a_j \val(z_j) \in \Z,
  \qquad
  v(z) = \mathrm{test}\big(\theta \le \score_v(z)\big).
\]
For multiplicities $\uses : J \to \N$, the unweighted majority $\MAJ(\uses)$ is the integer vote with $a_j = \uses(j)$ and $\theta = \lfloor (r+1)/2 \rfloor = \lceil r/2 \rceil$ where $r = \sum_j \uses(j)$, so $\mass(\MAJ(\uses)) = r$.

\begin{remark}[Representation equivalence, negations, constants, and ties]
\label{rem:representation}
Every acyclic depth-at-most-three real threshold DAG is represented without wire overhead: layer each gate by the length of a longest directed path from a raw input (1, 2, or 3), place constant gates in the first layer or absorb them into cutoffs (a $0$-wire gate outputs $1$ at cutoff $0$ and $0$ at cutoff $1$), and for each source--destination pair with $r$ parallel wires of weights $a_1, \dots, a_r$, store $\uses_g(i) = r$ and $\mathrm{weight}_g(i) = \sum_{\ell=1}^r a_\ell$.
Conversely, any positive multiplicity $r$ and aggregate weight $c$ can be realized by assigning $c$ to one wire and $0$ to the rest; zero net weight may waste wires, never buy a free dependence.
Skips need no copy gates since earlier nodes remain in the pool.
Negated incidences $a(1-x)$ convert affinely to weight $-a$ and cutoff shift $-a$; on the finite cube $\{0,1\}^n$, a strict inequality $> t$ converts to a weak inequality $\ge t'$ at the least achieved score strictly above $t$ (or a constant $0$ gate if none exists).
A top majority gate with $p_j$ positive and $q_j$ negated occurrences of node $j$ (plus optional constants or strict tie-breaking $\lfloor r/2 \rfloor + 1$) is an integer vote with $a_j = p_j - q_j$, shifted integer threshold, and $\ell_1$-mass $\sum_j |p_j - q_j| \le \sum_j (p_j + q_j) = r$.
Under $w + r \le C(n)$, Lemma~\ref{lem:cap-budget}(a) gives $w + r \le n^2$, so signed, strict, and complemented-literal majority variants all follow from Theorem~\ref{thm:main}(a).
\end{remark}

\subsection{The Coded Target Family and Block Schedule}
\label{sec:target}

For $m, s, h, r \in \N$, writing $[t] = \{0, 1, \dots, t-1\}$, define the finite index sets
\begin{align*}
  \mathrm{Address}(s) &= [s] \sqcup [s], &
  \mathrm{Positions}(s, h) &= \mathrm{Address}(s) \times [h], \\
  \mathrm{Inputs}(m, s, h, r) &= \mathrm{Positions}(s, h) \sqcup \big([m] \sqcup [r]\big),
\end{align*}
so $|\mathrm{Inputs}(m,s,h,r)| = 2sh + m + r$.
Given $y \in \Bit^{\mathrm{Positions}(s,h)}$, define $\mathrm{parities}(y) \in \Bit^{\mathrm{Address}(s)}$ by $\mathrm{parities}(y)_\kappa = \sum_{j \in [h]} y_{(\kappa, j)} \pmod 2$.
We serialize $\mathrm{Inputs}(m,s,h,r)$ into $\{0,1\}^n$ canonically: first the $s$ left groups and $s$ right groups of $\mathrm{Address}(s)$ in increasing group and within-group order, then the $m$ data bits in increasing index order, then the $r$ spare bits.
This ordering requires no length-dependent advice (and any coordinate permutation can be absorbed into layer $B$ at unchanged wire cost).

Given a field $K$ and bijection $\mathrm{enc} : \Bit^s \xrightarrow{\sim} K$, the \emph{coded function} on $x \in \Bit^m$ and $\omega = (u, v) \in \Bit^s \times \Bit^s$ is
\begin{equation}
\label{eq:coded}
  \mathrm{coded}_{\mathrm{enc}}(x, (u, v))
  \;=\; \sum_{j=0}^{s-1} v_j \cdot \mathrm{enc}^{-1}\!\left(\sum_{i=0}^{m-1} \tilde{x}_i\, \mathrm{enc}(u)^i\right)_j \;\in\; \Bit,
\end{equation}
where $\tilde{x}_i \in \{0,1\} \subset K$ is the image of $x_i$ in $K$.
Composing with group parities gives $\mathrm{andreev}_{\mathrm{enc}}(y, x, \zeta) = \mathrm{coded}_{\mathrm{enc}}(x, \mathrm{parities}(y))$.

\paragraph{Canonical irreducible modulus (\id{Field.lean}).}
For $s > 0$, identify $c \in \Bit^s$ with the monic degree-$s$ polynomial $\mathrm{cand}(c) = X^s + \sum_{i=0}^{s-1} c_i X^i \in \Bit[X]$, and order $\Bit^s$ lexicographically with low coefficients first ($c <_{\mathrm{lex}} c'$ iff $c_j = c'_j$ for all $j < i$ and $c_i = 0 < 1 = c'_i$ for some $i \in [s]$).
Because $\F_{2^s}$ has a primitive power basis over $\Bit$, its generator's minimal polynomial is monic and irreducible of degree $s$.
Hence the set of irreducible candidates is nonempty and has a unique lexicographic minimum $c^*(s)$.
Setting $\mu_s = \mathrm{cand}(c^*(s))$ and $K_s = \Bit[X]/(\mu_s)$, reduction modulo $\mu_s$ yields the canonical bijection
\[
  \mathrm{basis}_s : \Bit^s \xrightarrow{\;\sim\;} K_s, \qquad
  \mathrm{basis}_s(w) = \Big(\sum_{i=0}^{s-1} w_i X^i\Big) \bmod \mu_s.
\]

\paragraph{Integral block schedule (\id{Parameters.lean}).}
For $k \in \N$, define
\begin{align}
\label{eq:schedule}
  m(k) &= 2^{22} k^2 2^{3k}, &
  s(k) &= 128 k, &
  H(k) &= k 2^{3k}, &
  h(k) &= 2^{14} H(k), \notag\\
  L_0(k) &= k 2^{2k}, &
  E(k) &= 4 H(k), &
  W(k) &= k^2 2^{5k}, &
  b(k) &= 2 m(k) = 2^{23} k^2 2^{3k}.
\end{align}
Then $2 s(k) h(k) + m(k) = 256 k \cdot 2^{14} k 2^{3k} + 2^{22} k^2 2^{3k} = 2^{23} k^2 2^{3k} = b(k)$.
For every $n \in \N$, let $k = \mathrm{index}(n)$ be the least natural number with $n < b(k+1)$, so $b(k) \le n < b(k+1)$.
Setting $r(n) = n - b(k)$ yields $|\mathrm{Inputs}(m(k), s(k), h(k), r(n))| = n$.
With
\[
  N_0 \;=\; b(28) \;=\; 2^{107}\cdot 784 \;=\; 127{,}211{,}273{,}034{,}103{,}276{,}898{,}997{,}160{,}065{,}892{,}352,
\]
we define
\[
  F_n(z) \;=\;
  \begin{cases}
    \mathrm{andreev}_{\mathrm{basis}_{s(k)}}(z) & \text{if } n \ge N_0 \text{ (where } k = \mathrm{index}(n) \ge 28\text{)},\\
    0 & \text{if } n < N_0.
  \end{cases}
\]
For Corollary~\ref{cor:polyvote}, given fixed $A \in \N$, set $a = A+1$, $k_A = \mathrm{index}(\lfloor n/a^2 \rfloor)$, $u_A = a k_A$, and $t_A = 2^{k_A}$, using the decoupled block parameters
\begin{align}
\label{eq:decoupled}
  m(u, t) &= 2^{22} u^2 t^3, &
  H(u, t) &= u t^3, &
  h(u, t) &= 2^{14} u t^3, \notag\\
  L_0(u, t) &= u t^2, &
  E(u, t) &= 4 u t^3, &
  W(u, t) &= u^2 t^5.
\end{align}
Then $2 s(u_A) h(u_A, t_A) + m(u_A, t_A) = a^2 b(k_A) \le n$; putting $r_A(n) = n - a^2 b(k_A)$ and $N_A = a^2 b(28+A)$, we set $F^{(A)}_n(z) = \mathrm{andreev}_{\mathrm{basis}_{s(u_A)}}(z)$ for $n \ge N_A$ and $0$ for $n < N_A$.
On active lengths $m > n/64$ (for $a = 1$) and $F_n$ is nonconstant (setting $x_0 = 1$ and $x_i = 0$ for $i > 0$ gives the basis vector of $1 \in K_s$, pairing nontrivially with some $v$).

\subsection{Uniform Evaluation, Lean Loop Schedule, and Multitape Turing Machine Bit-Cost}
\label{sec:explicitP}

Both modulus search and field arithmetic are implemented purely over $s$-bit binary words (\id{Search.lean}, \id{Evaluator.lean}, \id{Program.lean}):
\begin{enumerate}
  \item \emph{Modulus search.} For $c, \alpha, \beta \in \Bit^s$, binary convolution $\mathrm{conv}(\alpha,\beta,d) = \sum_{i+j=d} \alpha_i \beta_j \pmod 2$ for $0 \le d \le 2s$ tests whether $\mathrm{pack}(\alpha)\,\mathrm{pack}(\beta) = \mathrm{cand}(c)$.
  Since $\deg(\mathrm{pack}(\alpha)) < s$, $\mathrm{cand}(c)$ is irreducible iff no pair $(\alpha,\beta) \in \Bit^s \times \Bit^s$ satisfies $\mathrm{pack}(\alpha)\,\mathrm{pack}(\beta) = \mathrm{cand}(c)$ (\id{trial\_correct}).
  Let $\mathrm{winner}(c)$ hold iff $\mathrm{trial}(c)$ holds and no $c' <_{\mathrm{lex}} c$ satisfies $\mathrm{trial}(c')$; XORing all winning words over $c \in \Bit^s$ yields $c^*(s)$ (\id{search\_correct}).
  \item \emph{Field arithmetic.} Given $c = c^*(s)$ and $\alpha \in \Bit^s$, multiplication by $X$ modulo $\mathrm{cand}(c)$ is the feedback shift $\mathrm{shift}(c, \alpha)_i = \alpha_{i-1} - \alpha_{s-1} c_i \pmod 2$ ($\alpha_{-1} = 0$).
  Iterating $\mathrm{shift}$ computes $\alpha X^j \bmod \mu_s$ ($0 \le j < s$); XORing selected shifts computes $\mathrm{multiply}(c, \alpha, \beta)$; iterating $\mathrm{multiply}(c, \cdot, u)$ from $(1,0,\dots,0)$ computes $u^i \bmod \mu_s$ ($0 \le i < m$); XORing the words with $x_i = 1$ and dotting with $v$ evaluates $F_n(z)$ (\id{evaluate\_correct}, \id{run\_correct}).
\end{enumerate}

\paragraph{Formal boundary.}
In \id{Program.lean} and \id{Work.lean}, a fixed first-order bounded-loop language (\id{Binary.\allowbreak Condition}, \id{Binary.\allowbreak Program}) over $s$-bit word registers (the closed witness \id{Program.witness} uses registers $0$--$3$, with no input-dependent syntax or oracle primitives) carries a syntactic padded loop-visit schedule \id{Binary.Loops}.
Lean formally verifies that \id{Program.witness} computes $F_n(z)$ at every length $n$ (\id{witness\_correct}) and that its syntactic visit count satisfies $\mathrm{work}(n) \le (n+2)^d$ (\id{work\_bound}, \id{PolynomialVote.\allowbreak uniform}), with exact upper-envelope degree $d = 7e + 30$: $d = 926$ at $e = 128$ ($a = 1$) and $d = 896(A+1) + 30$ at $e = 128(A+1)$.
Because \id{Program.lean} defines extensional word semantics separately from the syntactic schedule---without formalizing an operational Turing machine transition relation, input-tape encoding, or compiler cost---we now prove conventional deterministic polynomial-time ($\classP$) membership directly.

\begin{theorem}[Multitape Turing machine bit-cost; external proof]
\label{thm:tm-bitcost}
For $a = 1$ (giving $F$) and for each fixed $A \in \N$ with $a = A+1$ (giving $F^{(A)}$), there is a deterministic multitape Turing machine computing $F^{(A)}_n$ on serialized inputs of length $n$ in time $O_A\big((n+2)^{512a/3} \log^5(n+2)\big)$, and in particular in time $O((n+2)^{171})$ for the main family $F$.
Hence $F \in \classP$ and $F^{(A)} \in \classP$ for every fixed $A \in \N$.
\end{theorem}

\begin{proof}
Use a deterministic multitape Turing machine with a fixed number of work tapes (one tape or track per live $s$-bit word, loop counter, or index at each fixed nesting depth).
\begin{enumerate}
  \item \emph{Length measurement and block index.} A linear pass measures $n$ in binary ($O(n \log(n+2))$ time).
  If $n < N_A = a^2 b(28+A)$, output $0$.
  Otherwise compute $a^2 b(j) = a^2 2^{23} j^2 2^{3j}$ for $j = 1, 2, \dots$ until the first overshoot $a^2 b(k+1) > n$.
  Since $a^2 b(k) \le n$, we have $2^{3k} \le n$ and hence $k \le L/3$.
  Consecutive positive blocks satisfy $b(j+1)/b(j) = 8(1+1/j)^2 \le 32$, so every intermediate integer is at most $32n$ and fits in $L + 6$ bits.
  Thus finding $k$ and computing $s = 128 a k$, $h$, $m$, and $Q = 2^s$ takes $O_A(\log^3(n+2))$ bit steps.

  \item \emph{Bit-width bounds.} On the active branch $n \ge N_A$, $k \le L/3$ gives
  \[
    s = 128 a k \le \frac{128 a}{3} L, \qquad
    Q = 2^s \le n^{128 a / 3}, \qquad
    m, h, r \le n.
  \]
  Every word register holds $s$ bits, the data segment holds $m \le n$ bits, word counters up to $Q$ fit in $s+1$ bits, convolution indices up to $2s$ fit in $\lceil \log_2(2s+2) \rceil$ bits, and length arithmetic up to $32n$ fits in $L+6$ bits.
  All scalar registers therefore have $O_A(\log(n+2))$ bit-width, with no unit-cost giant integers.

  \item \emph{Bit-operation accounting.}
  Read the serialized input once, accumulating the $2s$ group parities $u, v \in \Bit^s$ on the fly and copying $x \in \Bit^m$ to a work tape in $O(n)$ steps.
  For the modulus search, an outer loop enumerates all $Q$ candidates $c \in \Bit^s$ by binary increment; for each $c$, $\mathrm{winner}(c)$ evaluates $\mathrm{trial}(c)$ and scans all $Q$ competing words $c' \in \Bit^s$ to exclude any $c' <_{\mathrm{lex}} c$ passing $\mathrm{trial}$; each $\mathrm{trial}$ scans all $Q^2$ pairs $(\alpha, \beta) \in \Bit^s \times \Bit^s$ and checks the $2s+1$ convolution coefficients over $O(s^2)$ index pairs.
  This executes four nested $Q$-loops around $O((s+1)^3)$ bit-index visits, costing $O(Q^4 (s+1)^3)$ visits.
  Next, materialize the running power $u^i$ and accumulator on two $s$-bit work tapes: for $i = 0, \dots, m-1$, conditionally XOR $u^i$ into the accumulator when $x_i = 1$, and update $u^{i+1} = \mathrm{multiply}(c^*, u^i, u)$ using $s$ shifts of $O(s)$ bits each (or at most $m^2 (s+1)^3$ visits even without caching previous powers).
  Finally, compute the inner product with $v$ in $O(s)$ steps.

  In total, the algorithm performs $O\big(n^2 + sh + Q^4 (s+1)^3 + m^2 (s+1)^3\big)$ visits.
  Scanning the relevant $O_A(\log(n+2))$-bit tracks and performing schoolbook counter arithmetic costs $O_A(\log^2(n+2))$ time per visit (including tape rewinds).
  Since $Q^4 \le n^{512a/3}$ and $s = O_A(\log(n+2))$, total deterministic multitape time is $O_A\big((n+2)^{512a/3} \log^5(n+2)\big)$, which is $O((n+2)^{171})$ for $a = 1$.
\end{enumerate}
\end{proof}

% =============================================================================
\section{Lattice Coupling, Coverage, and Fixed-Circuit Compression}
\label{sec:restriction}
% =============================================================================

Fix finite index sets $I$ (address positions), $D$ (data and padding), and $G$ (bottom nodes), together with gates $B = (B_g)_{g \in G}$ over $I \sqcup D$.
For any finite nonempty set $\Omega$ and $f : \Omega \to \R$, write $\E_{a \sim \Omega}[f(a)] = \frac{1}{|\Omega|} \sum_{a \in \Omega} f(a)$ (\id{Average.lean}).

\subsection{Integer Lattice Coupling with Equality Coins}
\label{sec:lattice}

For $M \in \N$, let $\Grid_M = \{-M, \dots, M\} \subset \Z$ be the centered grid of size $2M+1$, so $\E_{z \sim \Grid_M}[z] = 0$.
A \emph{mask} $\rho = (\mathrm{live}_\rho, \mathrm{fixed}_\rho)$ on $I$ specifies a live subset $\mathrm{live}_\rho \subseteq I$ and fixed values $\mathrm{fixed}_\rho \in \Bit^I$.
Given data $x \in \Bit^D$ and completion $a \in \Bit^I$, $\rho.\mathrm{fill}(x, a) \in \Bit^{I \sqcup D}$ sets $i \in I$ to $a_i$ if $i \in \mathrm{live}_\rho$ and $\mathrm{fixed}_\rho(i)$ otherwise, and sets $D$ to $x$.
A gate $g$ over $I \sqcup D$ is \emph{active} under $(x, \rho)$, written $\activeG(g, x, \rho)$, if $\exists a, b \in \Bit^I$ with $g(\rho.\mathrm{fill}(x, a)) \neq g(\rho.\mathrm{fill}(x, b))$.

Let $\orient(c) = 0$ if $c=0$, $+1$ if $c>0$, and $-1$ if $c<0$.
Fix grid radii $L_0, H \in \N$.
For gate shifts $\sigma \in \Grid_{L_0}^G$ and position coins $\tau \in \Grid_H^I$, define the \emph{bias} and \emph{coupled mask} $\mathrm{draw}(\sigma, \tau)$ by
\[
  \bias(\sigma, i) = \sum_{g \in G} \orient\big(c_{B_g}(i)\big)\, \sigma_g \in \Z,
\]
\[
  i \in \mathrm{live}_{\mathrm{draw}(\sigma, \tau)} \iff \bias(\sigma, i) = \tau_i,
  \qquad
  \mathrm{fixed}_{\mathrm{draw}(\sigma, \tau)}(i) = \mathrm{test}\big(\tau_i < \bias(\sigma, i)\big).
\]
Write $\sigma[g \leftarrow b]$ for $\sigma$ with coordinate $g$ updated to $b \in \Grid_{L_0}$.

\begin{lemma}[Coupled score monotonicity and unique active shift; \id{BiasedRestriction.lean}]
\label{lem:active-unique}
Fix $g \in G$, $x \in \Bit^D$, $\sigma \in \Grid_{L_0}^G$, and $\tau \in \Grid_H^I$.
\begin{enumerate}
  \item[(a)] For all $b < c$ in $\Grid_{L_0}$ and all completions $v, v' \in \Bit^I$,
  \[
    \score_{B_g}\!\big(\mathrm{draw}(\sigma[g \leftarrow b], \tau).\mathrm{fill}(x, v)\big)
    \;\le\;
    \score_{B_g}\!\big(\mathrm{draw}(\sigma[g \leftarrow c], \tau).\mathrm{fill}(x, v')\big).
  \]
  \item[(b)] Consequently, at most one shift $b \in \Grid_{L_0}$ satisfies $\activeG(B_g, x, \mathrm{draw}(\sigma[g \leftarrow b], \tau))$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), observe the elementary rounding monotonicity: for integers $z < z'$ and $t$ and bits $\beta, \beta' \in \Bit$,
\[
  \val\!\big(\text{if } z = t \text{ then } \beta \text{ else } \mathrm{test}(t < z)\big)
  \;\le\;
  \val\!\big(\text{if } z' = t \text{ then } \beta' \text{ else } \mathrm{test}(t < z')\big).
\]
Indeed, if $t < z'$ then $\text{RHS} = 1 \ge \text{LHS}$; otherwise $z < z' \le t$ gives $\text{LHS} = 0 \le \text{RHS}$.
Now compare $\score_{B_g}$ termwise over $I \sqcup D$.
Coordinates in $D$ are fixed to $x$ on both sides.
For $i \in I$, $\bias(\sigma[g \leftarrow c], i) - \bias(\sigma[g \leftarrow b], i) = \orient(c_{B_g}(i))(c - b)$.
If $c_{B_g}(i) = 0$, both terms vanish.
If $c_{B_g}(i) > 0$, then $\bias(\sigma[g \leftarrow b], i) < \bias(\sigma[g \leftarrow c], i)$, and multiplying the rounding inequality by $c_{B_g}(i) > 0$ gives the desired inequality.
If $c_{B_g}(i) < 0$, then $\bias(\sigma[g \leftarrow c], i) < \bias(\sigma[g \leftarrow b], i)$, and multiplying the reversed rounding inequality by $c_{B_g}(i) < 0$ again gives the desired inequality.
Summing over $I \sqcup D$ proves~(a).

For~(b), suppose $\activeG(B_g, x, \mathrm{draw}(\sigma[g \leftarrow b], \tau))$ holds and $b < c$.
Activity at $b$ yields $v \in \Bit^I$ with $t_{B_g} \le \score_{B_g}(\mathrm{draw}(\sigma[g \leftarrow b], \tau).\mathrm{fill}(x, v))$.
By~(a), every completion $v' \in \Bit^I$ at shift $c$ also has score $\ge t_{B_g}$, so $B_g$ is constant $1$ (inactive) at $c$.
\end{proof}

\begin{corollary}[Gate survival bound; \id{survival}]
\label{cor:survival}
For every $g \in G$, $x \in \Bit^D$, and $\tau \in \Grid_H^I$,
\[
  \E_{\sigma \sim \Grid_{L_0}^G}\!\Big[\ind\big[\activeG(B_g, x, \mathrm{draw}(\sigma, \tau))\big]\Big]
  \;\le\; \frac{1}{2L_0 + 1}.
\]
\end{corollary}

\begin{proof}
Resampling coordinate $g$ independently from $\Grid_{L_0}$ preserves the uniform average over $\Grid_{L_0}^G$.
For each fixed $\sigma$, Lemma~\ref{lem:active-unique}(b) leaves at most one active choice among the $2L_0 + 1$ values of $b \in \Grid_{L_0}$.
\end{proof}

\subsection{Bias Variance, Coverage Deficit, and Simultaneous Good Mask}
\label{sec:coverage}

Now specialize $I = K \times [h]$ (later $K = \mathrm{Address}(s)$, $|K| = 2s$).
A group $\kappa \in K$ is \emph{missed} by $\rho$ if $(\kappa, j) \notin \mathrm{live}_\rho$ for all $j \in [h]$; write $\lost(\rho) = \{\kappa \in K : \kappa \text{ is missed by } \rho\}$.
For weights $d : G \to \N$, define the \emph{active charge}
\[
  \charge(B, x, d, \rho) \;=\; \sum_{g \in G} d(g)\,\ind\big[\activeG(B_g, x, \rho)\big].
\]

\begin{lemma}[Bias second moment; \id{bias\_variance}]
\label{lem:bias-var}
For every position $i \in I$,
\[
  \E_{\sigma \sim \Grid_{L_0}^G}\!\big[\bias(\sigma, i)^2\big]
  \;\le\; L_0^2 \sum_{g \in G} \uses_{B_g}(i).
\]
\end{lemma}

\begin{proof}
Write $\bias(\sigma, i) = \sum_{g \in G} f_g(\sigma_g)$ where $f_g(z) = \orient(c_{B_g}(i))\, z$.
Cross terms $g \neq g'$ vanish by independence and $\E[\sigma_g] = 0$.
For diagonal terms, if $\uses_{B_g}(i) = 0$ then $f_g(\sigma_g) = 0$; otherwise $\uses_{B_g}(i) \ge 1$ and $f_g(\sigma_g)^2 \le L_0^2 \le \uses_{B_g}(i)\, L_0^2$.
\end{proof}

\begin{lemma}[Group miss cost; \id{geometric\_cost}, \id{miss\_cost}]
\label{lem:miss-cost}
Let $H > 0$. For every $\sigma \in \Grid_{L_0}^G$ and every group $\kappa \in K$,
\[
  h \cdot \E_{\tau \sim \Grid_H^{K \times [h]}}\!\Big[\ind\big[\kappa \in \lost(\mathrm{draw}(\sigma, \tau))\big]\Big]
  \;\le\; (2H + 1) + \frac{1}{H^2} \sum_{j \in [h]} \bias(\sigma, (\kappa, j))^2.
\]
\end{lemma}

\begin{proof}
For any $\lambda \ge 1$ and $t \in \N$, Bernoulli's inequality gives $t/\lambda \le (1 + 1/\lambda)^t$, so multiplying by $(1 - 1/\lambda)^t \ge 0$ yields $(t/\lambda)(1 - 1/\lambda)^t \le (1 - 1/\lambda^2)^t \le 1$, i.e., $t(1 - 1/\lambda)^t \le \lambda$.

Fix $\sigma$ and $\kappa$, let $T = \{j \in [h] : |\bias(\sigma, (\kappa, j))| \le H\}$, and put $P = \E_\tau[\ind[\kappa \in \lost(\mathrm{draw}(\sigma, \tau))]] \le 1$.
Every $j \in T$ has $\bias(\sigma, (\kappa, j)) \in \Grid_H$, so the independent coin $\tau_{(\kappa, j)}$ misses it with probability $1 - 1/(2H+1)$.
Thus $P \le (1 - 1/(2H+1))^{|T|}$, and applying the inequality above at $\lambda = 2H+1$ gives $|T| \cdot P \le 2H + 1$.
Every $j \notin T$ has $|\bias(\sigma, (\kappa, j))| > H$, so $h - |T| \le \sum_{j \in [h]} \bias(\sigma, (\kappa, j))^2 / H^2$.
Since $P \le 1$ and $h - |T| \ge 0$, we obtain $h P = |T| P + (h - |T|) P \le (2H+1) + (h - |T|)$.
\end{proof}

\begin{proposition}[Simultaneous good mask; \id{good\_mask}]
\label{prop:good-mask}
Assume $\sum_{g \in G} \sum_{i \in K \times [h]} \uses_{B_g}(i) \le W$ and $\sum_{g \in G} d(g) \le W$.
Let $h, H, q, E > 0$ satisfy
\[
  4 W \;\le\; E(2L_0 + 1)
  \qquad\text{and}\qquad
  4\Big(|K|(2H+1) H^2 + W L_0^2\Big) \;\le\; q h H^2.
\]
Then for every $x \in \Bit^D$, there exists a mask $\rho$ on $K \times [h]$ with $|\lost(\rho)| \le q$ and $\charge(B, x, d, \rho) \le E$.
\end{proposition}

\begin{proof}
By Corollary~\ref{cor:survival} and linearity (\id{expected\_charge}), $\E_{\sigma}[\charge(B, x, d, \mathrm{draw}(\sigma, \tau))] \le W/(2L_0 + 1) \le E/4$ for every $\tau$, hence also after averaging over $\tau$.
Summing Lemma~\ref{lem:miss-cost} over $\kappa \in K$, averaging over $\sigma$, and applying Lemma~\ref{lem:bias-var} (\id{expected\_lost}) gives
\[
  h \cdot \E_{\sigma, \tau}\big[|\lost(\mathrm{draw}(\sigma, \tau))|\big]
  \;\le\; |K|(2H+1) + \frac{W L_0^2}{H^2}
  \;\le\; \frac{q h}{4},
\]
so $\E_{\sigma, \tau}[|\lost|] \le q/4$.
The nonnegative sum
\[
  \Phi(\sigma, \tau)
  \;=\; E \cdot |\lost(\mathrm{draw}(\sigma, \tau))| + q \cdot \charge(B, x, d, \mathrm{draw}(\sigma, \tau))
\]
therefore satisfies $\E_{\sigma, \tau}[\Phi] \le Eq/2 \le Eq$.
Pick $(\sigma^*, \tau^*)$ minimizing $\Phi$; then $\rho = \mathrm{draw}(\sigma^*, \tau^*)$ has $\Phi(\sigma^*, \tau^*) \le Eq$, whence $|\lost(\rho)| \le q$ and $\charge(B, x, d, \rho) \le E$.
\end{proof}

\subsection{Wire Accounting, Address Charts, and Fixed-Circuit Descriptors}
\label{sec:dictionary}

Fix a shared $\THR^3$ circuit $(B_{\mathrm{phys}}, M, T)$ on $\mathcal{X} = \mathrm{Inputs}(m, s, h, r)$, written as $\mathrm{Positions}(s, h) \sqcup D$ with $D = [m] \sqcup [r]$.
Define the \emph{augmented bottom family} (\id{Layer.augment} in \id{Accounting.lean}) indexed by $G = \mathrm{Nodes}(B_{\mathrm{phys}}) = \mathcal{X} \sqcup [W_{B_{\mathrm{phys}}}]$: set $B_i = \mathrm{copy}_i$ for $i \in \mathcal{X}$ and $B_j = (B_{\mathrm{phys}})_j$ for $j \in [W_{B_{\mathrm{phys}}}]$.
Then $B$ computes $B_{\mathrm{phys}}.\mathrm{run}(z)$ on every input $z$, and $\sum_{g \in G} \wires(B_g) = |\mathcal{X}| + \wires(B_{\mathrm{phys}})$.
Define the \emph{price} of each $g \in G$ by $\price(g) = \wires(B_g) + \sum_{\ell \in [W_M]} \uses_{M_\ell}(g)$.
Reversing the double sum gives the exact identity (\id{price\_sum}):
\begin{equation}
\label{eq:price-sum}
  \sum_{g \in G} \price(g) \;=\; |\mathcal{X}| + \wires(B_{\mathrm{phys}}) + \wires(M).
\end{equation}
Thus $\price(g)$ charges both the incoming wires of $B_g$ and its full outgoing multiplicity into $M$, while the virtual raw copies add $|\mathcal{X}| = n$, absorbed into $W$ before exporting the physical cap.

\paragraph{Charts and faces (\id{Faces.lean}).}
Given a mask $\rho$ on $K \times [h]$ ($K = \mathrm{Address}(s)$), choose one live position $\mathrm{selectLive}(\rho, \kappa) \in [h]$ for each $\kappa \notin \lost(\rho)$ and set $\mathrm{selectLive}(\rho, \kappa) = \bot$ for $\kappa \in \lost(\rho)$.
The \emph{chart} of $\rho$ is
\[
  \chart(\rho) \;=\; \big(\mathrm{selectLive}(\rho),\; \mathrm{rem}(\rho)\big) \;\in\; \big([h] \sqcup \{\bot\}\big)^K \times \Bit^K,
\]
where $\mathrm{rem}(\rho)_\kappa = \sum_{j \in [h],\, \mathrm{selectLive}(\rho,\kappa) \neq j} \mathrm{fixed}_\rho(\kappa, j) \pmod 2$.
There are $|\mathrm{Chart}(K, h)| = (2(h+1))^{|K|}$ possible charts (\id{chart\_size}).

For data $x \in \Bit^D$ and address $\omega \in \Bit^K$, define $\mathrm{rep}(\rho, x, \omega) \in \Bit^{(K \times [h]) \sqcup D}$ by placing $\omega_\kappa - \mathrm{rem}(\rho)_\kappa \pmod 2$ at $(\kappa, j)$ when $\mathrm{selectLive}(\rho, \kappa) = j$, placing $\mathrm{fixed}_\rho(\kappa, j)$ at every other position in $K \times [h]$, and placing $x$ on $D$.
Since only live positions change, each $\mathrm{rep}(\rho, x, \omega)$ is a valid completion $\rho.\mathrm{fill}(x, b)$ (\id{rep\_fill}).
Define the \emph{face} of a chart $c = (\pi, \gamma)$ by $\face(c) = \{\omega \in \Bit^K : \forall \kappa,\; \pi(\kappa) = \bot \implies \omega_\kappa = \gamma_\kappa\}$.
Immediately (\id{rep\_diff}, \id{rep\_parities}, \id{face\_size}):
\begin{enumerate}
  \item For every $\omega \in \face(\chart(\rho))$, $\mathrm{parities}(\mathrm{rep}(\rho, x, \omega)) = \omega$.
  \item If $|\lost(\rho)| \le q$, then $2^{|K|} \le |\face(\chart(\rho))| \cdot 2^q$, i.e., $|\face(\chart(\rho))| \ge 2^{|K| - q}$ (exact cardinality $2^{|K| - |\lost(\rho)|}$; \id{face\_size} proves the inequality directly).
  \item If $\chart(\rho) = \chart(\rho')$, then for any $x, x' \in \Bit^D$, all $p \in (K \times [h]) \sqcup D$, and all $\omega, \omega' \in \Bit^K$,
  \begin{equation}
  \label{eq:samediff}
    \val\big(\mathrm{rep}(\rho, x, \omega)_p\big) - \val\big(\mathrm{rep}(\rho, x, \omega')_p\big)
    \;=\;
    \val\big(\mathrm{rep}(\rho', x', \omega)_p\big) - \val\big(\mathrm{rep}(\rho', x', \omega')_p\big),
  \end{equation}
  because both sides equal $\val(\omega_\kappa - \gamma_\kappa) - \val(\omega'_\kappa - \gamma_\kappa)$ at selected live positions and $0$ everywhere else.
\end{enumerate}

\paragraph{Changing rows in a fixed circuit (\id{Dictionary.lean}, \id{Residual.lean}, \id{Accounting.lean}).}
Let $\Omega$ be a finite domain (specifically $\Omega = \Bit^{\mathrm{Address}(s)}$).
Two maps $X, Y : \Omega \to \Bit^I$ satisfy $\mathrm{SameDiff}(X, Y)$ if $\val(X(\omega)_i) - \val(X(\omega')_i) = \val(Y(\omega)_i) - \val(Y(\omega')_i)$ for all $i \in I$ and $\omega, \omega' \in \Omega$.
A Boolean function $f : \Omega \to \Bit$ \emph{varies} if $\exists \omega, \omega'$ with $f(\omega) \neq f(\omega')$; its \emph{tally} (acceptance rank) is $\tally(f) = |\{\omega \in \Omega : f(\omega) = 1\}| \in \{0, \dots, |\Omega|\}$.

\begin{lemma}[Nested threshold cuts and book propagation; \id{Gate.cut\_unique}, \id{book\_determines}]
\label{lem:nested-cuts}
Let $g$ be a fixed real threshold gate on $I$ and suppose $X, Y : \Omega \to \Bit^I$ satisfy $\mathrm{SameDiff}(X, Y)$.
\begin{enumerate}
  \item[(a)] If $\tally(g \circ X) = \tally(g \circ Y)$, then $g \circ X = g \circ Y$ identically on $\Omega$.
  \item[(b)] For any gate family $F = (F_i)_{i \in \mathcal{I}}$ over $I$, define its \emph{book} on $X$ by
  \[
    \book(F, X) \;=\; \big\{(i, \tally(F_i \circ X)) : i \in \mathcal{I},\; F_i \circ X \text{ varies on } \Omega\big\}.
  \]
  If $\mathrm{SameDiff}(X, Y)$ and $\book(F, X) = \book(F, Y)$, then $\mathrm{SameDiff}(F \circ X, F \circ Y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), $\mathrm{SameDiff}(X, Y)$ gives $\score_g(X(\omega)) - \score_g(X(\omega')) = \score_g(Y(\omega)) - \score_g(Y(\omega'))$ for all $\omega, \omega' \in \Omega$.
Let $S = \{\omega : t_g \le \score_g(X(\omega))\}$ and $T = \{\omega : t_g \le \score_g(Y(\omega))\}$, so $|S| = |T|$.
If $S \not\subseteq T$, pick $\omega_0 \in S \setminus T$; then for every $\omega \in T$, $\score_g(Y(\omega)) \ge t_g > \score_g(Y(\omega_0))$ implies $\score_g(X(\omega)) = \score_g(X(\omega_0)) + \score_g(Y(\omega)) - \score_g(Y(\omega_0)) > t_g$, so $\omega \in S$.
Thus $T \subseteq S$, and $|S| = |T|$ forces $S = T$ (and symmetrically if $S \subseteq T$). Hence $g \circ X = g \circ Y$.

For~(b), fix $i \in \mathcal{I}$.
If $\tally(F_i \circ X) = \tally(F_i \circ Y)$, part~(a) gives $F_i \circ X = F_i \circ Y$.
Otherwise $i$ cannot appear in $\book(F, X) = \book(F, Y)$, so both $F_i \circ X$ and $F_i \circ Y$ are constant on $\Omega$ and have zero pairwise differences.
\end{proof}

Any varying gate $g$ over $I$ must read a varying source $i$ with $\uses_g(i) > 0$, hence $\wires(g) > 0$ (\id{Gate.changes}, \id{Gate.positive}).
For any $c : \mathcal{I} \to \N$, the set $\mathrm{Names}(c) = \{i \in \mathcal{I} : c(i) > 0\}$ has $|\mathrm{Names}(c)| \le \sum_i c(i)$ (\id{names\_bound}).
For our fixed circuit $(B, M, T)$ (with $B$ augmented):
define $\mathrm{finalCost}$ on $\mathrm{Nodes}(T)$ by assigning $\wires(B_g)$ to bottom nodes, $\wires(M_\ell)$ to middle gates, and $\wires(T_r)$ to top gates (summing to $\sum_g \wires(B_g) + \wires(M) + \wires(T) \le W$), and for $j \in \{\bot\} \sqcup \mathrm{Nodes}(T)$ (where $\mathrm{child}_\bot \equiv 1$), set $\mathrm{label}(j) = \bot$ if $j = \bot$ or $\mathrm{finalCost}(j) = 0$, and $\mathrm{label}(j) = j$ otherwise.
A \emph{descriptor} of budget $E$ over $\Omega$ is a $4$-tuple $p = (\mathcal{B}_1, \mathcal{B}_2, \lambda, \tau_{\mathrm{out}})$ where $\mathcal{B}_1 \subseteq \mathrm{Names}(\wires \circ B) \times \{0, \dots, |\Omega|\}$ and $\mathcal{B}_2 \subseteq \mathrm{Names}(\wires \circ M) \times \{0, \dots, |\Omega|\}$ have size at most $E$, $\lambda \in \{\bot\} \sqcup \mathrm{Names}(\mathrm{finalCost})$, and $\tau_{\mathrm{out}} \in \{0, \dots, |\Omega|\}$.

\begin{proposition}[Descriptor existence, uniqueness, and cardinality]
\label{prop:descriptor}
Let $B$ be the augmented bottom family and assume $\sum_g \wires(B_g) + \wires(M) + \wires(T) \le W$.
\begin{enumerate}
  \item[(a)] \emph{(Existence; \id{record\_exists}.)} Let $x \in \Bit^D$ and $\rho$ be a mask on $I$ with $\charge(B, x, \price, \rho) \le E$. For any $Z : \Omega \to \Bit^{I \sqcup D}$ whose values all lie in $\{\rho.\mathrm{fill}(x, b) : b \in \Bit^I\}$ and any $j \in \{\bot\} \sqcup \mathrm{Nodes}(T)$,
  \[
    \big(\book(B, Z),\; \book(M, B \circ Z),\; \mathrm{label}(j),\; \tally(\mathrm{child}_j(\mathrm{out} \circ Z))\big)
  \]
  is a valid descriptor of budget $E$.
  \item[(b)] \emph{(Uniqueness; \id{recorded\_unique}.)} If $Z, Z' : \Omega \to \Bit^{I \sqcup D}$ satisfy $\mathrm{SameDiff}(Z, Z')$ and $(Z, j)$ and $(Z', j')$ produce the same descriptor $p$, then $\mathrm{child}_j(\mathrm{out} \circ Z) = \mathrm{child}_{j'}(\mathrm{out} \circ Z')$ identically on $\Omega$.
  \item[(c)] \emph{(Cardinality; \id{descriptor\_bound}.)} The total number of descriptors of budget $E$ is at most $((W + 1)(|\Omega| + 1))^{2E + 1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part~(a).} Every $g \in G$ for which $B_g \circ Z$ varies is active under $(x, \rho)$ and has $\wires(B_g) \ge 1$, so $|\book(B, Z)| \le \sum_{g : \activeG(B_g, x, \rho)} \wires(B_g) \le \charge(B, x, \price, \rho) \le E$.
Every middle gate $M_\ell$ for which $M_\ell \circ (B \circ Z)$ varies has some source $g_\ell \in G$ with $\activeG(B_{g_\ell}, x, \rho)$ and $\uses_{M_\ell}(g_\ell) \ge 1$, so
\begin{align*}
  |\book(M, B \circ Z)|
  &\;\le\; \sum_{\ell} \sum_{g : \activeG(B_g, x, \rho)} \uses_{M_\ell}(g) \\
  &\;=\; \sum_{g : \activeG(B_g, x, \rho)} \sum_\ell \uses_{M_\ell}(g)
  \;\le\; \charge(B, x, \price, \rho) \;\le\; E.
\end{align*}

\emph{Part~(b).} By Lemma~\ref{lem:nested-cuts}(b), $\mathrm{SameDiff}(Z, Z')$ and equal bottom and middle books yield $\mathrm{SameDiff}(M.\mathrm{run} \circ B \circ Z, M.\mathrm{run} \circ B \circ Z')$ (retained nodes inherit $\mathrm{SameDiff}$ directly).
Compare $f = \mathrm{child}_j(\mathrm{out} \circ Z)$ and $f' = \mathrm{child}_{j'}(\mathrm{out} \circ Z')$, which share tally $\tau_{\mathrm{out}}$ and label $\lambda$.
Every varying node in $\mathrm{Nodes}(T)$ has $\mathrm{finalCost} > 0$.
If $\lambda = \bot$, then $f$ and $f'$ are constant on $\Omega$ with the same tally, hence equal.
If $\lambda = i \in \mathrm{Names}(\mathrm{finalCost})$, then $j = j' = i$.
If $i$ is retained from $\mathrm{Nodes}(M)$, summing $\val(f(\omega)) - \val(f(\omega')) = \val(f'(\omega)) - \val(f'(\omega'))$ over $\omega' \in \Omega$ gives $|\Omega|\,\val(f(\omega)) - \tally(f) = |\Omega|\,\val(f'(\omega)) - \tally(f')$, so $f = f'$ (\id{tally\_eq\_of\_diff}).
If $i$ is a fresh gate in $T$, Lemma~\ref{lem:nested-cuts}(a) gives $f = f'$.

\emph{Part~(c).} For any finite set $U$ and $E \in \N$, the number of subsets of size at most $E$ is $\sum_{i=0}^E \binom{|U|}{i} \le (|U| + 1)^E$ (comparing $\binom{|U|}{i} \le |U|^i \le \binom{E}{i}|U|^i$ termwise, \id{binomial\_bound}, \id{small\_bound}).
Taking $U_1 = \mathrm{Names}(\wires \circ B) \times \{0, \dots, |\Omega|\}$ gives $|U_1| + 1 \le W(|\Omega|+1) + 1 \le (W+1)(|\Omega|+1)$, yielding at most $((W+1)(|\Omega|+1))^E$ choices for each of $\mathcal{B}_1$ and $\mathcal{B}_2$, times $(W+1)(|\Omega|+1)$ choices for $(\lambda, \tau_{\mathrm{out}})$.
\end{proof}

Proposition~\ref{prop:descriptor} requires neither width/fan-out bounds nor rounding over continuum real weights: the fixed circuit's weights enter solely through nested cut orderings over $\Omega$.

% =============================================================================
\section{Discriminator Lemma, Gram Packing, and Worst-Case Lower Bounds}
\label{sec:worstcase}
% =============================================================================

\subsection{Signed-Mass Discriminator Lemma}
\label{sec:discriminator}

\begin{lemma}[Discriminator lemma; \id{Vote.margin}, \id{Vote.discriminator}]
\label{lem:discriminator}
Let $v = (a, \theta)$ be an integer vote on a finite pool $J$ with $\mass(v) = S$.
For any map $Z : \Omega \to \Bit^J$ and nonnegative $p : \Omega \to \R_{\ge 0}$, there exists $j \in \{\bot\} \sqcup J$ (with $\mathrm{child}_\bot(Z, \omega) = 1$ and $\mathrm{child}_i(Z, \omega) = Z(\omega)_i$) such that
\[
  \sum_{\omega \in \Omega} p(\omega)
  \;\le\; (2S + 1)\,\left|\sum_{\omega \in \Omega} p(\omega)\,\sgn\big(v(Z(\omega))\big)\,\sgn\big(\mathrm{child}_j(Z, \omega)\big)\right|.
\]
\end{lemma}

\begin{proof}
Set $\mathrm{offset}(v) = 1 - 2\theta + \sum_{i \in J} a_i$ and $\mathrm{lin}_v(z) = \sum_{i \in J} a_i \sgn(z_i)$.
Since $1 + \sgn(b) = 2\val(b)$, we have $\mathrm{offset}(v) + \mathrm{lin}_v(z) = 1 + 2(\score_v(z) - \theta)$.
By integrality of $\score_v(z)$ and $\theta$, $\score_v(z) \ge \theta$ gives $1 + 2(\score_v(z) - \theta) \ge 1$ while $\score_v(z) \le \theta - 1$ gives $1 + 2(\score_v(z) - \theta) \le -1$; hence
\begin{equation}
\label{eq:margin}
  \sgn(v(z))\,\big(\mathrm{offset}(v) + \mathrm{lin}_v(z)\big) \;\ge\; 1.
\end{equation}
Also $|\mathrm{lin}_v(z)| \le \sum_{i \in J} |a_i| = S$.
Put $c_j = \sum_\omega p(\omega)\,\sgn(v(Z(\omega)))\,\sgn(\mathrm{child}_j(Z, \omega))$ and let $j^*$ maximize $|c_j|$.
If $v \circ Z \equiv b$ is constant on $\Omega$, then $|c_\bot| = \sum_\omega p(\omega) \le (2S+1)|c_{j^*}|$.
Otherwise pick $\omega_0, \omega_1 \in \Omega$ with $v(Z(\omega_0)) = 0$ and $v(Z(\omega_1)) = 1$; applying~\eqref{eq:margin} at $\omega_0$ and $\omega_1$ yields $|\mathrm{offset}(v)| \le S + 1$.
Summing $p(\omega) \le p(\omega)\,\sgn(v(Z(\omega)))\,(\mathrm{offset}(v) + \mathrm{lin}_v(Z(\omega)))$ over $\Omega$ gives
\[
  \sum_{\omega \in \Omega} p(\omega)
  \;\le\; \mathrm{offset}(v)\, c_\bot + \sum_{i \in J} a_i c_i
  \;\le\; (S + 1)|c_{j^*}| + \sum_{i \in J} |a_i|\,|c_{j^*}|
  \;=\; (2S + 1)|c_{j^*}|. \qedhere
\]
\end{proof}

\subsection{Pairwise Coherence and Face-Supported Packing}
\label{sec:packing}

\begin{lemma}[Pairwise coherence of the AGHP code; \id{char\_sum}, \id{coded\_pair}]
\label{lem:coded-pair}
Let $K$ be a field with bijection $\mathrm{enc} : \Bit^s \xrightarrow{\sim} K$.
For any distinct messages $x \neq y \in \Bit^m$,
\[
  \left|\sum_{\omega \in \Bit^{\mathrm{Address}(s)}} \sgn\big(\mathrm{coded}_{\mathrm{enc}}(x, \omega)\big)\,\sgn\big(\mathrm{coded}_{\mathrm{enc}}(y, \omega)\big)\right|
  \;\le\; (m - 1)\, 2^s.
\]
\end{lemma}

\begin{proof}
Write $\omega = (u, v) \in \Bit^s \times \Bit^s$, $P_x(X) = \sum_{i=0}^{m-1} \tilde{x}_i X^i \in K[X]$, and $q_x(u) = \mathrm{enc}^{-1}(P_x(\mathrm{enc}(u))) \in \Bit^s$, so $\mathrm{coded}_{\mathrm{enc}}(x, (u, v)) = \langle v, q_x(u) \rangle_{\Bit}$.
For any $a, b \in \Bit^s$, character orthogonality over $\Bit^s$ gives
\[
  \sum_{v \in \Bit^s} \sgn(\langle v, a \rangle)\,\sgn(\langle v, b \rangle) \;=\; 2^s\,\ind[a = b]
\]
(if $a_i \neq b_i$, translating $v \mapsto v + e_i$ negates the sum).
Summing over $v$ then $u$ yields
\[
  \sum_{u, v \in \Bit^s} \sgn\big(\langle v, q_x(u) \rangle\big)\,\sgn\big(\langle v, q_y(u) \rangle\big)
  \;=\; 2^s \cdot \big|\{u \in \Bit^s : (P_x - P_y)(\mathrm{enc}(u)) = 0\}\big|.
\]
Since $x \neq y$, $P_x - P_y \in K[X]$ is nonzero of degree at most $m - 1$, so it has at most $m - 1$ roots in $K$, and injectivity of $\mathrm{enc}$ bounds the cardinality by $m - 1$.
\end{proof}

\begin{lemma}[Gram packing; \id{gram\_pack}]
\label{lem:gram-pack}
Let $\mathcal{S}$ be finite, let $f : \mathcal{S} \times \Omega \to \R$ and $g : \Omega \to \R$, and let $B > 0$, $M, N, R \ge 0$ satisfy $2 R M \le B^2$.
If $\sum_{\omega} f(x, \omega)^2 \le N$ and $|\sum_{\omega} f(x, \omega) g(\omega)| \ge B$ for all $x \in \mathcal{S}$, $|\sum_{\omega} f(x, \omega) f(y, \omega)| \le M$ for distinct $x, y \in \mathcal{S}$, and $\sum_{\omega} g(\omega)^2 \le R$, then $|\mathcal{S}| \cdot B^2 \le 2 N R$.
\end{lemma}

\begin{proof}
For each $x \in \mathcal{S}$, choose $u_x \in \{-1, +1\}$ such that $u_x \sum_\omega f(x, \omega) g(\omega) = |\sum_\omega f(x, \omega) g(\omega)| \ge B$.
Set $F(\omega) = \sum_{x \in \mathcal{S}} u_x f(x, \omega)$.
By Cauchy--Schwarz,
\[
  |\mathcal{S}|^2 B^2
  \;\le\; \Big(\sum_{\omega} F(\omega) g(\omega)\Big)^2
  \;\le\; \Big(\sum_{\omega} F(\omega)^2\Big)\Big(\sum_{\omega} g(\omega)^2\Big)
  \;\le\; R\big(|\mathcal{S}| N + |\mathcal{S}|^2 M\big).
\]
Since $2RM \le B^2$, $|\mathcal{S}|^2 B^2 / 2 \le |\mathcal{S}|^2(B^2 - RM) \le |\mathcal{S}| N R$; cancelling $|\mathcal{S}|$ gives $|\mathcal{S}| B^2 \le 2NR$.
\end{proof}

\begin{lemma}[Face-supported packing; \id{face\_pack}]
\label{lem:face-pack}
Let $K$ be a field with bijection $\mathrm{enc} : \Bit^s \xrightarrow{\sim} K$, let $\face \subseteq \Bit^{\mathrm{Address}(s)}$ satisfy $2^{2s} \le |\face| \cdot 2^q$, and let $\psi : \Bit^{\mathrm{Address}(s)} \to \Bit$.
Let $C > 0$ satisfy $2 \cdot 2^q C^2 m \le 2^s$.
Then any $\mathcal{T} \subseteq \Bit^m$ satisfying
\[
  |\face| \;\le\; C \left|\sum_{\omega \in \face} \sgn\big(\mathrm{coded}_{\mathrm{enc}}(x, \omega)\big)\,\sgn(\psi(\omega))\right|
  \qquad \forall x \in \mathcal{T}
\]
has cardinality $|\mathcal{T}| \le 2 \cdot 2^q C^2$.
\end{lemma}

\begin{proof}
Set $\Omega = \Bit^{\mathrm{Address}(s)}$, $f(x, \omega) = \sgn(\mathrm{coded}_{\mathrm{enc}}(x, \omega))$, and $g(\omega) = \ind[\omega \in \face]\,\sgn(\psi(\omega))$.
Apply Lemma~\ref{lem:gram-pack} with $R = |\face|$, $N = R \cdot 2^q \ge 2^{2s}$, $M = m \cdot 2^s$ (Lemma~\ref{lem:coded-pair}), and $B = R / C$.
Since $2 \cdot 2^q C^2 m \le 2^s$ and $2^{2s} \le R \cdot 2^q$,
\[
  2 R M \cdot 2^q C^2 \;=\; (2 \cdot 2^q C^2 m) \cdot R \cdot 2^s \;\le\; 2^{2s} \cdot R \;\le\; R^2 \cdot 2^q,
\]
giving $2RM \le (R/C)^2 = B^2$.
Lemma~\ref{lem:gram-pack} concludes $|\mathcal{T}| (R/C)^2 \le 2 (R \cdot 2^q) R$, i.e., $|\mathcal{T}| \le 2 \cdot 2^q C^2$.
\end{proof}

\subsection{Finite Exclusion Theorem and Proofs of the Worst-Case Bounds}
\label{sec:worst-proofs}

\begin{theorem}[Finite vote exclusion; \id{finite\_vote}]
\label{thm:finite-vote}
Let $K$ be a field with bijection $\mathrm{enc} : \Bit^s \xrightarrow{\sim} K$, and suppose positive integers $h, H, q, E$ and $L_0 \in \N$ satisfy
\begin{align}
  4 W &\;\le\; E(2L_0 + 1), \label{eq:b-out}\\
  4\big(2s (2H+1) H^2 + W L_0^2\big) &\;\le\; q h H^2, \label{eq:b-cov}\\
  2 \cdot 2^q (2S + 1)^2 m &\;\le\; 2^s, \label{eq:b-gap}\\
  2 \cdot 2^q (2S + 1)^2 \cdot (2(h+1))^{2s} \cdot \big((W+1)(2^{2s}+1)\big)^{2E+1} &\;<\; 2^m. \label{eq:b-cnt}
\end{align}
Then for every shared $\THR^3$ circuit $(B_{\mathrm{phys}}, M, T)$ on $\mathcal{X} = \mathrm{Inputs}(m, s, h, r)$ and every integer vote $v$ on $\mathrm{Nodes}(T)$ with $|\mathcal{X}| + \wires(B_{\mathrm{phys}}) + \wires(M) + \wires(T) \le W$ and $\mass(v) \le S$, the function $z \mapsto v(\mathrm{out}(z))$ does not equal $\mathrm{andreev}_{\mathrm{enc}}(z)$ on all of $\Bit^{\mathcal{X}}$.
\end{theorem}

\begin{proof}
Suppose for contradiction that $v(\mathrm{out}(z)) = \mathrm{andreev}_{\mathrm{enc}}(z)$ for all $z$.
Let $B = \mathrm{augment}(B_{\mathrm{phys}})$, so both the address-position incidence sum of $B$ and $\sum_g \price(g)$ are at most $W$ by~\eqref{eq:price-sum}.

For each $x \in \Bit^m$, extend $x$ by $0$ on the $r$ spare bits to $\bar{x} \in \Bit^{[m] \sqcup [r]}$.
By~\eqref{eq:b-out}, \eqref{eq:b-cov}, and Proposition~\ref{prop:good-mask}, there exists a mask $\rho_x$ on $\mathrm{Positions}(s, h)$ with $|\lost(\rho_x)| \le q$ and $\charge(B, \bar{x}, \price, \rho_x) \le E$.
Let $Z_x(\omega) = \mathrm{rep}(\rho_x, \bar{x}, \omega)$ and $\face_x = \face(\chart(\rho_x))$.
On $\face_x$, $\mathrm{parities}(Z_x(\omega)) = \omega$, so $v(\mathrm{out}(Z_x(\omega))) = \mathrm{coded}_{\mathrm{enc}}(x, \omega)$.
Lemma~\ref{lem:discriminator} with $p(\omega) = \ind[\omega \in \face_x]$ gives $j_x \in \{\bot\} \sqcup \mathrm{Nodes}(T)$ such that $\psi_x(\omega) = \mathrm{child}_{j_x}(\mathrm{out}(Z_x(\omega)))$ satisfies
\[
  |\face_x| \;\le\; (2S + 1) \left|\sum_{\omega \in \face_x} \sgn\big(\mathrm{coded}_{\mathrm{enc}}(x, \omega)\big)\,\sgn(\psi_x(\omega))\right|.
\]
By Proposition~\ref{prop:descriptor}(a), $(Z_x, j_x)$ admits a descriptor $p_x$ of budget $E$.

Set $\mathrm{key}(x) = (\chart(\rho_x), p_x)$.
Whenever $\mathrm{key}(u) = \mathrm{key}(x)$, we have $\chart(\rho_u) = \chart(\rho_x)$ (so $\face_u = \face_x$ and $\mathrm{SameDiff}(Z_u, Z_x)$ by~\eqref{eq:samediff}) and $p_u = p_x$; Proposition~\ref{prop:descriptor}(b) then forces $\psi_u = \psi_x$.
Thus every $u \in \mathrm{key}^{-1}(\mathrm{key}(x))$ correlates with the fixed predictor $\psi_x$ on $\face_x$ (of size $\ge 2^{2s-q}$) with factor $2S+1$.
By~\eqref{eq:b-gap} and Lemma~\ref{lem:face-pack}, every fiber of $\mathrm{key}$ has size at most $2 \cdot 2^q (2S+1)^2$.
Multiplying by the number of keys ($(2(h+1))^{2s}$ charts times $((W+1)(2^{2s}+1))^{2E+1}$ descriptors by Proposition~\ref{prop:descriptor}(c)) bounds $2^m$ by the left-hand side of~\eqref{eq:b-cnt}, a contradiction.
\end{proof}

\begin{lemma}[Block budget verification; \id{Schedule.Block.make}]
\label{lem:block-make}
Let $k, t, S \in \N$ satisfy $k \ge 28$, $1 \le t \le 2^k$, and $2S + 1 \le 2^{32k}$.
Then the decoupled block parameters~\eqref{eq:decoupled} with $s = 128k$ and $q = k$ satisfy~\eqref{eq:b-out}--\eqref{eq:b-cnt}.
\end{lemma}

\begin{proof}
We check the four inequalities:
\begin{enumerate}
  \item \emph{Outgoing~\eqref{eq:b-out}:} $4 W = 4 k^2 t^5 = (4 k t^3)(k t^2) = E L_0 \le E(2L_0 + 1)$.
  \item \emph{Coverage~\eqref{eq:b-cov}:} Since $W L_0^2 = k^4 t^9 = k H^3$, $H = k t^3 \ge 1$, and $2s = 256k$,
  \[
    4\big(2s(2H+1)H^2 + W L_0^2\big)
    \;\le\; 4\big(256k \cdot 3 H^3 + k H^3\big)
    \;=\; 3076\, k H^3
    \;\le\; 2^{14} k H^3 \;=\; k h H^2.
  \]
  \item \emph{Gap~\eqref{eq:b-gap}:} Since $k \ge 28$ and $t \le 2^k$, $m = 2^{22} k^2 t^3 \le 2^k (2^k)^2 (2^k)^3 = 2^{6k}$, so $2 \cdot 2^k (2S+1)^2 m \le 2^{1 + k + 64k + 6k} = 2^{71k + 1} \le 2^{128k} = 2^s$.
  \item \emph{Count~\eqref{eq:b-cnt}:} Using $k \ge 28$ and $t \le 2^k$, we have $2 \cdot 2^k (2S+1)^2 \le 2^{66k}$, $h = 2^{14} k t^3 \le 2^{5k}$ (so $2(h+1) \le 2^{5k+2} \le 2^{7k}$), and $W = k^2 t^5 \le 2^{7k}$ (so $(W+1)(2^{2s}+1) \le 2^{7k+1} \cdot 2^{256k+1} \le 2^{265k}$).
  Hence the base-two logarithm of the left-hand side of~\eqref{eq:b-cnt} is at most
  \[
    66k + 256k \cdot 7k + (8 k t^3 + 1) \cdot 265k
    \;=\; 331 k + 1792 k^2 + 2120 k^2 t^3
    \;\le\; 4243 k^2 t^3 \;<\; 2^{22} k^2 t^3 \;=\; m. \qedhere
  \]
\end{enumerate}
\end{proof}

\begin{lemma}[Physical-to-augmented wire budget]
\label{lem:cap-budget}
\begin{enumerate}
  \item[(a)] (\id{cap\_cube}, \id{cap\_budget}.) For every $n \ge N_0$ with $k = \mathrm{index}(n)$ and every $w \in \N$ with $w \le C(n)$, we have $n + w \le W(k)$, $w \le n^2$, and $2n^2 + 1 \le 2^{32k}$.
  \item[(b)] (\id{PolynomialVote.wires}, \id{PolynomialVote.mass}.) For fixed $A \in \N$ with $a = A+1$, every $n \ge N_A$ with $k_A = \mathrm{index}(\lfloor n/a^2 \rfloor)$ and $u_A = a k_A$, and every $w \in \N$ with $w \le C(n)/a^2$, we have $n + w \le W(u_A, 2^{k_A})$ and $2 n^A + 1 \le 2^{32 u_A}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), $n \ge b(28)$ gives $k \ge 28$ and $b(k) \le n < b(k+1)$.
Since $k+1 \le 2k$, $n < 2^{23}(2k)^2(2 \cdot 2^k)^3 = 2^{28} k^2 2^{3k} \le 2^{6k}$, giving $2n^2 + 1 \le 2^{12k+2} \le 2^{32k}$ and $2n \le 2^{29} k^2 2^{3k} \le 2^{2k} k^2 2^{3k} = W(k)$.
Also $n \ge b(k) \ge 2^k$ gives $k \le L$.
Cubing $w \le n^{5/3}/(2^{48} L^{4/3})$ yields $2^{144} w^3 L^4 \le n^5$, whence
\[
  (2w)^3 \cdot 2^{140} k^4 \;=\; 2^{143} w^3 k^4 \;\le\; 2^{144} w^3 L^4 \;\le\; n^5
  \;\le\; \big(2^{28} k^2 2^{3k}\big)^5 \;=\; W(k)^3 \cdot 2^{140} k^4.
\]
Thus $2w \le W(k)$, so $n + w \le W(k)$.
Finally, $W(k) = k^2 2^{5k} \le (2^{23} k^2 2^{3k})^2 = b(k)^2 \le n^2$, so $w \le n^2$.

For~(b), $n \ge N_A$ implies $k_A \ge 28 + A$, so $u_A = a k_A \ge 28$, $a \le k_A \le 2^{k_A}$, and $n < a^2 b(k_A + 1) \le 2^{28} u_A^2 2^{3 k_A} \le 2^{8 k_A}$, giving $2 n^A + 1 \le 2^{8 k_A A + 2} \le 2^{32 u_A}$, $2n \le W(u_A, 2^{k_A})$, and $k_A \le L$.
Cubing $w a^2 \le C(n)$ gives $2^{144} (w a^2)^3 L^4 \le n^5$, whence
\[
  (2w)^3 \cdot 2^{140} k_A^4 a^4 \;\le\; 2^{144} (w a^2)^3 k_A^4 \;\le\; n^5
  \;\le\; \big(2^{28} u_A^2 2^{3k_A}\big)^5 \;=\; W(u_A, 2^{k_A})^3 \cdot 2^{140} k_A^4 a^4,
\]
giving $2w \le W(u_A, 2^{k_A})$ and therefore $n + w \le W(u_A, 2^{k_A})$.
\end{proof}

\begin{proof}[Proofs of Theorem~\ref{thm:main}, Corollary~\ref{cor:maj4}, and Corollary~\ref{cor:polyvote}]
Theorem~\ref{thm:tm-bitcost} establishes $F, F^{(A)} \in \classP$.
For Theorem~\ref{thm:main}(a), Lemma~\ref{lem:cap-budget}(a), Lemma~\ref{lem:block-make} ($t = 2^k$, $S = n^2$), and Theorem~\ref{thm:finite-vote} ($\mathrm{enc} = \mathrm{basis}_{s(k)}$) exclude any vote of mass $\le n^2$ (\id{vote\_lower\_bound}).
Theorem~\ref{thm:main}(b) follows by choosing the unit vote $a_j = 1$, $a_{i \neq j} = 0$, $\theta = 1$ of mass $1 \le n^2$ (\id{thr3\_lower\_bound}).
For Corollary~\ref{cor:maj4}, $w + \sum_j \uses(j) \le C(n)$ implies both $w \le C(n)$ and $\mass(\MAJ(\uses)) = \sum_j \uses(j) \le n^2$ by Lemma~\ref{lem:cap-budget}(a), so Theorem~\ref{thm:main}(a) applies (\id{maj4\_lower\_bound}).
Corollary~\ref{cor:polyvote} follows identically from Lemma~\ref{lem:cap-budget}(b), Lemma~\ref{lem:block-make} at $(u_A, 2^{k_A})$ with $S = n^A$, and Theorem~\ref{thm:finite-vote} (\id{PolynomialVote.lower\_bound}).
\end{proof}

% =============================================================================
\section{Full-Uniform Average-Case Lower Bounds}
\label{sec:uniform}
% =============================================================================

We now analyze the same family $F_n$ under the uniform distribution over $\{0,1\}^n$.

\subsection{Fair One-Per-Group Masks and Density Second Moment}
\label{sec:fair}

Let $K$ be finite and $h \ge 1$.
Write $\mathrm{Picks}(K, h) = [h]^K$ and $\mathrm{Board}(K, h) = \Bit^{K \times [h]}$.
For $r \in \mathrm{Picks}(K, h)$ and $t, y \in \mathrm{Board}(K, h)$, let $\mathrm{force}(r, t, y)$ replace coordinate $(\kappa, r(\kappa))$ with $t_{(\kappa, r(\kappa))}$ for each $\kappa \in K$ while keeping all other coordinates equal to $y$.
Define the density and mixture
\[
  \rho_{r, t}(y) \;=\; \prod_{\kappa \in K} 2\,\ind\big[y_{(\kappa, r(\kappa))} = t_{(\kappa, r(\kappa))}\big],
  \qquad
  \mu_t(y) \;=\; \E_{r \sim \mathrm{Picks}(K, h)}\!\big[\rho_{r, t}(y)\big].
\]

\begin{lemma}[Exact forcing, fair completion, and density second moment; \id{Fair.lean}]
\label{lem:fair-moment}
For every $r, r' \in \mathrm{Picks}(K, h)$, $t \in \mathrm{Board}(K, h)$, and $f : \mathrm{Board}(K, h) \to \R$:
\begin{enumerate}
  \item[(a)] $\E_{y}[f(\mathrm{force}(r, t, y))] = \E_y[f(y)\,\rho_{r, t}(y)]$. Moreover, for a uniform fresh word $w \in \Bit^K$ (writing $\tilde{w}_{(\kappa, j)} = w_\kappa$), $\E_y \E_w[f(\mathrm{force}(r, \tilde{w}, y))] = \E_y[f(y)]$.
  \item[(b)] $\E_y[\rho_{r, t}(y)\,\rho_{r', t}(y)] = \prod_{\kappa \in K} (1 + \ind[r(\kappa) = r'(\kappa)])$, hence $\E_y[\mu_t(y)] = 1$ and $\E_y[\mu_t(y)^2] = (1 + 1/h)^{|K|}$.
  \item[(c)] If $f(y)^2 \le 1$ for all $y$, $\delta \ge 0$, and $(1 + 1/h)^{|K|} \le 1 + \delta^2$, then $|\E_r \E_y[f(\mathrm{force}(r, t, y))] - \E_y[f(y)]| \le \delta$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~(a).} Every board $y$ matching $t$ on $\{(\kappa, r(\kappa))\}$ has $2^{|K|}$ preimages under $z \mapsto \mathrm{force}(r, t, z)$, while non-matching boards have $0$; dividing by $2^{|K|h}$ gives $\E_y[f(\mathrm{force}(r, t, y))] = \E_y[f(y)\rho_{r,t}(y)]$ (\id{forced\_sum}).
Averaging $\rho_{r, \tilde{w}}(y)$ over $w \in \Bit^K$ factors across $\kappa$ into $\prod_\kappa \E_{b \sim \Bit}[2\ind[y_{(\kappa, r(\kappa))} = b]] = 1$ (\id{fair\_completion}).

\emph{Part~(b).} By independence across groups $\kappa \in K$, $\E_y[\rho_{r,t}(y)\rho_{r',t}(y)]$ factors over $\kappa$; within group $\kappa$, the factor is $2$ if $r(\kappa) = r'(\kappa)$ (taking values $4$ and $0$ equally often) and $1 \cdot 1 = 1$ if $r(\kappa) \neq r'(\kappa)$ (\id{cross}).
Taking $f \equiv 1$ in~(a) gives $\E_y[\mu_t] = 1$, and averaging over independent uniform $r, r' \in [h]^K$ gives
\[
  \E_y\big[\mu_t(y)^2\big]
  \;=\; \E_{r, r'} \prod_{\kappa \in K} \big(1 + \ind[r(\kappa) = r'(\kappa)]\big)
  \;=\; \prod_{\kappa \in K} \Big(1 + \frac{1}{h}\Big)
  \;=\; \Big(1 + \frac{1}{h}\Big)^{|K|}.
\]

\emph{Part~(c).} By~(a), $\E_r \E_y[f(\mathrm{force}(r, t, y))] - \E_y[f(y)] = \E_y[f(y)(\mu_t(y) - 1)]$.
Cauchy--Schwarz and~(b) bound its square by $\E_y[f^2]\,\E_y[(\mu_t - 1)^2] \le 1 \cdot ((1+1/h)^{|K|} - 1) \le \delta^2$.
\end{proof}

\subsection{Sandwiching Gate Survival and Unconditioned Packing Average}
\label{sec:fair-slice}

Define the \emph{fair mask} $\mathrm{restrict}(r, y)$ on $K \times [h]$ with live set $\{(\kappa, r(\kappa)) : \kappa \in K\}$ and fixed board $y$.
Every group has a unique live coordinate, so $\face(\chart(\mathrm{restrict}(r, y))) = \Bit^K$ (\id{all\_words}), and translating by $\mathrm{rem}(\mathrm{restrict}(r, y))$ shows $\E_y \E_{\omega \sim \Bit^K}[F(\mathrm{rep}(\mathrm{restrict}(r, y), x, \omega))] = \E_y[F(y, x)]$ (\id{Fair.complete}).

\begin{lemma}[Fair gate survival and charge; \id{sandwich}, \id{fair\_survival}, \id{fair\_charge}]
\label{lem:fair-survival}
Assume $\delta \ge 0$ and $(1 + 1/h)^{|K|} \le 1 + \delta^2$.
Then for every real threshold gate $g$ over $(K \times [h]) \sqcup D$ and $x \in \Bit^D$,
\[
  \E_{r, y}\!\Big[\ind\big[\activeG(g, x, \mathrm{restrict}(r, y))\big]\Big] \;\le\; 2\delta,
\]
and hence for any gate family $B = (B_i)_{i \in G}$ and $d : G \to \N$, $\E_{r, y}[\charge(B, x, d, \mathrm{restrict}(r, y))] \le 2\delta \sum_{i \in G} d(i)$.
\end{lemma}

\begin{proof}
Set $\mathrm{high}(g)_p = \mathrm{test}(c_g(p) \ge 0)$ and $\mathrm{low}(g)_p = \mathrm{test}(c_g(p) < 0)$ for $p \in K \times [h]$.
For every $(r, y)$ and completion $v$, comparing live coordinates termwise gives
\[
  \score_g\big(\mathrm{force}(r, \mathrm{low}(g), y), x\big)
  \;\le\; \score_g\big(\mathrm{restrict}(r, y).\mathrm{fill}(x, v)\big)
  \;\le\; \score_g\big(\mathrm{force}(r, \mathrm{high}(g), y), x\big).
\]
Writing $\mathrm{out}_g(z) = \val(g(z, x)) \in \{0, 1\}$, we claim
\[
  \ind\big[\activeG(g, x, \mathrm{restrict}(r, y))\big]
  \;\le\; \mathrm{out}_g\big(\mathrm{force}(r, \mathrm{high}(g), y)\big) - \mathrm{out}_g\big(\mathrm{force}(r, \mathrm{low}(g), y)\big):
\]
if $\mathrm{out}_g$ is $1$ at $\mathrm{low}(g)$ then every completion yields $1$ (inactive), if $\mathrm{out}_g$ is $0$ at $\mathrm{high}(g)$ then every completion yields $0$ (inactive), and otherwise $\text{RHS} = 1 \ge \text{LHS}$.
Taking $\E_{r,y}$ and applying Lemma~\ref{lem:fair-moment}(c) to $\mathrm{high}(g)$ and $\mathrm{low}(g)$ gives $\E_{r,y}[\ind[\activeG]] \le (\E_y[\mathrm{out}_g] + \delta) - (\E_y[\mathrm{out}_g] - \delta) = 2\delta$.
Linearity gives the charge bound.
\end{proof}

\begin{lemma}[Unconditioned packing average; \id{pack\_average}]
\label{lem:pack-average}
Let $K$ be a field with bijection $\mathrm{enc} : \Bit^s \xrightarrow{\sim} K$, let $\mathcal{A}$ be finite, and let $\mathrm{key} : \Bit^m \to \mathcal{A}$, $\mathrm{guess} : \Bit^m \to (\Bit^{\mathrm{Address}(s)} \to \Bit)$, and $\mathrm{cost} : \Bit^m \to \N$ satisfy: $\mathrm{cost}(x), \mathrm{cost}(x') \le E$ and $\mathrm{key}(x) = \mathrm{key}(x')$ imply $\mathrm{guess}(x) = \mathrm{guess}(x')$.
Assume $C, E > 0$, $2 C^2 m \le 2^s$, and $2 C^2 |\mathcal{A}| \cdot C \le 2^m$.
Then
\[
  \E_{x \sim \Bit^m} \E_{\omega \sim \Bit^{\mathrm{Address}(s)}}\!\Big[\sgn\big(\mathrm{coded}_{\mathrm{enc}}(x, \omega)\big)\,\sgn\big(\mathrm{guess}(x)(\omega)\big)\Big]
  \;\le\; \frac{2}{C} + \frac{\E_{x \sim \Bit^m}[\mathrm{cost}(x)]}{E}.
\]
\end{lemma}

\begin{proof}
Put $\gamma(x) = \E_\omega[\sgn(\mathrm{coded}_{\mathrm{enc}}(x, \omega))\,\sgn(\mathrm{guess}(x)(\omega))] \le 1$ and $\mathrm{Bad} = \{x \in \Bit^m : \mathrm{cost}(x) \le E \text{ and } \gamma(x) \ge 1/C\}$.
On each key fiber inside $\mathrm{Bad}$, all $x$ share the same predictor $\mathrm{guess}(x)$ and achieve correlation $\ge 1/C$ over all of $\Bit^{\mathrm{Address}(s)}$; Lemma~\ref{lem:face-pack} at $q = 0$ bounds each fiber by $2 C^2$, so $|\mathrm{Bad}| \le 2 C^2 |\mathcal{A}| \le 2^m / C$ and $\Prb_x[x \in \mathrm{Bad}] \le 1/C$.
Every $x \in \Bit^m$ satisfies the pointwise bound $\gamma(x) \le 1/C + \ind[x \in \mathrm{Bad}] + \mathrm{cost}(x)/E$ (checking the three cases $\mathrm{cost}(x) > E$, $x \in \mathrm{Bad}$, and $\gamma(x) < 1/C$).
Averaging over $x \sim \Bit^m$ gives the claim.
\end{proof}

\subsection{Proofs of Theorem~\ref{thm:uniform} and Corollary~\ref{cor:twosided}}
\label{sec:uniform-proofs}

\begin{theorem}[Finite uniform correlation bound; \id{Fair.uniform\_finite}]
\label{thm:uniform-finite}
Let $K$ be a field with bijection $\mathrm{enc} : \Bit^s \xrightarrow{\sim} K$, let $n > 0$, and suppose $(m, s, h, W, S = n^2)$ satisfies~\eqref{eq:b-out}--\eqref{eq:b-cnt} with parameters $(H, L_0, q, E)$.
Assume $\delta \ge 0$ and $(1 + 1/h)^{2s} \le 1 + \delta^2$.
Then for every shared $\THR^3$ circuit $(B_{\mathrm{phys}}, M, T)$ on $\mathcal{X} = \mathrm{Inputs}(m, s, h, r)$ with $|\mathcal{X}| + w_B + w_M + w_T \le W$, and every node $j \in \mathrm{Nodes}(T)$,
\[
  \E_{z \sim \Bit^{\mathcal{X}}}\!\Big[\sgn\big(\mathrm{andreev}_{\mathrm{enc}}(z)\big)\,\sgn\big(\mathrm{out}_j(z)\big)\Big]
  \;\le\; \frac{2}{n} + \frac{2\delta \big(|\mathcal{X}| + w_B + w_M\big)}{E}.
\]
\end{theorem}

\begin{proof}
Let $B = \mathrm{augment}(B_{\mathrm{phys}})$ and $R(z) = \sgn(\mathrm{andreev}_{\mathrm{enc}}(z))\,\sgn(\mathrm{out}_j(z))$.
Fix an arbitrary spare assignment $\zeta \in \Bit^r$ and write $d(x) = (x, \zeta)$ and $\rho(r, y) = \mathrm{restrict}(r, y)$.
By \id{Fair.complete} and transposing finite averages,
\[
  \E_{x, y}\big[R(y, d(x))\big]
  \;=\; \E_{r, y} \E_{x} \E_{\omega \sim \Bit^{\mathrm{Address}(s)}}\!\big[R(\mathrm{rep}(\rho(r, y), d(x), \omega))\big].
\]
Hold $(r, y)$ fixed, write $\rho = \rho(r, y)$, $Z_x(\omega) = \mathrm{rep}(\rho, d(x), \omega)$, $\mathrm{cost}_{r,y}(x) = \charge(B, d(x), \price, \rho)$, and $\mathrm{guess}_{r,y}(x)(\omega) = \mathrm{out}_j(Z_x(\omega))$.
Since $\face(\chart(\rho)) = \Bit^{\mathrm{Address}(s)}$, we have $\mathrm{andreev}_{\mathrm{enc}}(Z_x(\omega)) = \mathrm{coded}_{\mathrm{enc}}(x, \omega)$ for every $\omega$.
For each $x$ with $\mathrm{cost}_{r,y}(x) \le E$, Proposition~\ref{prop:descriptor}(a) supplies a descriptor $\mathrm{key}_{r,y}(x)$ of budget $E$ (and a dummy descriptor otherwise).
Because $\rho$ is fixed across $x$, Proposition~\ref{prop:descriptor}(b) ensures that equal keys among low-cost messages yield identical predictors $\mathrm{guess}_{r,y}$.

At $C = n$, since $n^3 \le (2n^2+1)^2$, the budget inequalities~\eqref{eq:b-gap} and~\eqref{eq:b-cnt} at $S = n^2$ imply $2 n^2 m \le 2^s$ and $2 n^2 |\mathcal{A}| \cdot n \le 2^m$ (\id{dict\_budget}, using $|\mathcal{A}| \le ((W+1)(2^{2s}+1))^{2E+1}$ from Proposition~\ref{prop:descriptor}(c)).
Lemma~\ref{lem:pack-average} therefore bounds the inner average for every $(r, y)$ by $2/n + \E_x[\mathrm{cost}_{r,y}(x)]/E$.
Averaging over $(r, y)$, transposing $\E_{r,y}$ and $\E_x$ (\id{combine}), and applying Lemma~\ref{lem:fair-survival} with~\eqref{eq:price-sum} for each $x$ yields
\[
  \E_{x, y}\big[R(y, d(x))\big]
  \;\le\; \frac{2}{n} + \frac{\E_x \E_{r, y}[\mathrm{cost}_{r,y}(x)]}{E}
  \;\le\; \frac{2}{n} + \frac{2\delta(|\mathcal{X}| + w_B + w_M)}{E}. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
Note that $\E_z[\sgn(f)\sgn(g)] = 2\Prb[f = g] - 1$ (\id{agreement\_sign}).
For part~(a), let $n \ge N_0$ and $k = \mathrm{index}(n) \ge 28$.
Whenever $0 < 2d \le h$, letting $t = 1/h$, Bernoulli's inequality gives $(1-dt)(1+t)^d \le (1-t^2)^d \le 1 \le 1 + dt(1-2dt) = (1-dt)(1+2dt)$, so $(1+1/h)^d \le 1 + 2d/h$ (\id{moment\_bound}).
At $d = 2s(k) = 256k$ and $h = h(k) = 2^{14} k 2^{3k}$, this gives $(1 + 1/h(k))^{2s(k)} \le 1 + 512k / (2^{14} k 2^{3k}) \le 1 + 2^{-3k} = 1 + \delta^2$ for $\delta = 2^{-3k/2}$ (\id{scale\_moment}).
Substituting $\delta = 2^{-3k/2}$ and $E(k) = 4k 2^{3k}$ into Theorem~\ref{thm:uniform-finite} (using Lemmas~\ref{lem:block-make} and~\ref{lem:cap-budget}(a)) gives
\[
  2\Prb[F_n = \mathrm{out}_j] - 1
  \;\le\; \frac{2}{n} + \frac{2 \cdot 2^{-3k/2} (n + w_B + w_M)}{4 k 2^{3k}}
  \;=\; \frac{2}{n} + \frac{n + w_B + w_M}{2k\, 2^{9k/2}}.
\]

For part~(b), fix $0 < \varepsilon \le 1$, set $a = \lfloor 2^{30}/\varepsilon \rfloor + 1 > 2^{30}/\varepsilon$ and $N(\varepsilon) = \max\{N_0, b(a)\}$.
For $n \ge N(\varepsilon)$, $k = \mathrm{index}(n)$ satisfies $k \ge 28$ and $\varepsilon k > 2^{30}$.
From $n \le 2^{28} k^2 2^{3k}$ and $k \le L$, raising to the $3/2$ power gives $n^{3/2} \le 2^{42} k^3 2^{9k/2}$, whence $U(n) = n^{3/2}/(2^{44} L^2) \le k 2^{9k/2}$ (\id{cap\_estimate}).
Thus $w \le \varepsilon U(n)$ gives $w \le \varepsilon k 2^{9k/2}$, so $2w \le 2 k 2^{9k/2} \le k^2 2^{5k} = W(k)$ and $n + w \le W(k)$.
Moreover, $n \ge 2^k \ge k$ gives $\varepsilon n > 2^{30} > 4$, so $2/n < \varepsilon / 2$; and $k^2 \le 2^k \le 2^{3k/2}$ for $k \ge 28$ (\id{big\_scale}) together with $2^{28} \le \varepsilon k$ gives $n \le 2^{28} k^2 2^{3k} \le \varepsilon k 2^{9k/2}$.
Part~(a) then yields
\[
  2\Prb[F_n = \mathrm{out}_j] - 1
  \;\le\; \frac{2}{n} + \frac{n + w}{2k\, 2^{9k/2}}
  \;<\; \frac{\varepsilon}{2} + \frac{2\varepsilon k 2^{9k/2}}{2k\, 2^{9k/2}}
  \;<\; 2\varepsilon,
\]
whence $\Prb[F_n = \mathrm{out}_j] < 1/2 + \varepsilon$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:twosided}]
Theorem~\ref{thm:uniform}(b) gives $\Prb[F_n = \mathrm{out}_j] < 1/2 + \varepsilon$.
For the lower bound, we realize $1 - \mathrm{out}_j(z)$ within $\varepsilon U(n)$ wires and apply Theorem~\ref{thm:uniform}(b).
If node $j$ is a gate, drop all layers above $j$'s layer (replacing them by empty width-$0$ layers) and complement gate $j$ in place: if $j$ is identically $1$, replace it by a $0$-wire gate of cutoff $1$; otherwise let $M_< < t_j$ be the maximum achieved score strictly below $t_j$, negate all effective weights, and set cutoff $-M_<$.
This uses at most $w \le \varepsilon U(n)$ wires.
If $j$ is a raw input bit $z_i$, a single depth-$1$ inverter (weight $-1$ on input $i$, cutoff $0$) computes $1 - z_i$ using $1$ wire.
Since $n \ge N(\varepsilon)$ implies $k \ge 28$, $\varepsilon k > 2^{30}$, $n \ge b(k) = 2^{23} k^2 2^{3k}$, and $L \le 6k$ (as $n \le 2^{6k}$),
\[
  \varepsilon U(n)
  \;=\; \frac{\varepsilon n^{3/2}}{2^{44} L^2}
  \;\ge\; \frac{2^{30}}{k} \cdot \frac{2^{34.5} k^3 2^{4.5k}}{2^{44} \cdot 36 k^2}
  \;=\; \frac{2^{20.5} \cdot 2^{4.5k}}{36} \;>\; 1.
\]
Applying Theorem~\ref{thm:uniform}(b) to the $1$-wire inverter gives $\Prb[F_n = 1 - \mathrm{out}_j] < 1/2 + \varepsilon$, i.e., $\Prb[F_n = \mathrm{out}_j] > 1/2 - \varepsilon$.
\end{proof}

% =============================================================================
\section{Machine Verification in Lean 4}
\label{sec:lean}
% =============================================================================

The \id{ThresholdLowerBounds} library checks the exact wire bounds for the layer model, including the free vote, the charged majority, and the rescaled families.
It checks the finite correlation bound and the one-sided agreement inequality, as well as the evaluator and its polynomial loop count.
Table~\ref{tab:lean-map} lists the corresponding declarations.
The comparisons derived from other papers in Section~\ref{sec:related} are separate calculations.

\paragraph{Three steps proved in prose.}
Remark~\ref{rem:representation} converts an acyclic circuit with skips and parallel edges to the layer model without adding wires.
Theorem~\ref{thm:tm-bitcost} gives a polynomial bit-cost bound for a multitape Turing machine that implements the evaluator.
Corollary~\ref{cor:twosided} applies the one-sided result to a complemented output within the same wire budget.

\begin{table}[t]
\centering
\caption{Lean~4 declarations for the layer model and evaluator. Theorem~\ref{thm:uniform}(a) substitutes the block parameters into \id{Fair.uniform\_finite}. The last row checks arithmetic only.}
\label{tab:lean-map}
\footnotesize
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.22\textwidth} >{\raggedright\arraybackslash}p{0.26\textwidth} >{\raggedright\arraybackslash}X @{}}
\toprule
Paper result & Lean module(s) & Verified Lean declaration(s) \\
\midrule
Thm.~\ref{thm:main}, Cor.~\ref{cor:maj4} & \id{ExplicitP.lean}, \id{MainTheorem.lean} & \id{explicit\_P\_lower\_bound}, \id{vote\_lower\_bound}, \id{thr3\_lower\_bound}, \id{maj4\_lower\_bound} \\
Corollary~\ref{cor:polyvote} & \id{PolynomialVote.lean} & \id{PolynomialVote.uniform}, \id{PolynomialVote.lower\_bound} \\
Theorem~\ref{thm:uniform} & \id{Uniform.lean}, \id{UniformFinite.lean} & \id{uniform\_thr3\_lower\_bound}, \id{Fair.uniform\_finite} \\
Section~\ref{sec:models} models & \id{Models.lean} & \id{Gate}, \id{Layer}, \id{Network}, \id{Vote}, \id{Vote.majority}, \id{andreev} \\
Modulus \& evaluator & \id{Field.lean}, \id{Search.lean}, \id{Evaluator.lean} & \id{Binary.passes\_iff}, \id{Binary.exists\_passing}, \id{Binary.search\_correct}, \id{Binary.evaluate\_correct}, \id{Binary.run\_correct} \\
Loop schedule & \id{Work.lean}, \id{Program.lean} & \id{Binary.Loops.bounded}, \id{Binary.Program.witness\_correct}, \id{Binary.Program.work\_bound}, \id{Binary.uniform\_evaluation} \\
Lemma~\ref{lem:active-unique}, Cor.~\ref{cor:survival} & \id{BiasedRestriction.lean} & \id{coupled\_score}, \id{active\_unique}, \id{survival} \\
Lem.~\ref{lem:bias-var}--\ref{lem:miss-cost}, Prop.~\ref{prop:good-mask} & \id{Coverage.lean}, \id{Slice.lean} & \id{bias\_variance}, \id{miss\_cost}, \id{expected\_charge}, \id{expected\_lost}, \id{good\_mask} \\
Lem.~\ref{lem:nested-cuts}, Prop.~\ref{prop:descriptor} & \id{Dictionary.lean}, \id{Residual.lean}, \id{Accounting.lean}, \id{Faces.lean} & \id{Gate.cut\_unique}, \id{book\_determines}, \id{record\_exists}, \id{recorded\_unique}, \id{descriptor\_bound}, \id{price\_sum}, \id{face\_size} \\
Lemma~\ref{lem:discriminator} & \id{Discriminator.lean} & \id{Vote.margin}, \id{Vote.discriminator} \\
Lemmas~\ref{lem:coded-pair}--\ref{lem:face-pack} & \id{CodedSlice.lean}, \id{Gram.lean}, \id{Packing.lean} & \id{coded\_pair}, \id{gram\_pack}, \id{face\_pack} \\
Theorem~\ref{thm:finite-vote} & \id{FiniteTheorem.lean} & \id{finite\_vote} \\
Lemmas~\ref{lem:block-make}--\ref{lem:cap-budget} & \id{Parameters.lean}, \id{MainTheorem.lean} & \id{Schedule.Block.make}, \id{Schedule.budget}, \id{cap\_cube}, \id{cap\_budget} \\
Lemmas~\ref{lem:fair-moment}--\ref{lem:pack-average} & \id{Fair.lean}, \id{FairSlice.lean}, \id{UniformPacking.lean} & \id{Fair.fair\_completion}, \id{Fair.second\_moment}, \id{Fair.discrepancy}, \id{Fair.fair\_survival}, \id{Fair.pack\_average} \\
Section~\ref{sec:open} targets & \id{HigherDepths.lean} & \id{HigherDepths.total}, \id{HigherDepths.closed\_form}, \id{HigherDepths.slack}, \id{HigherDepths.endpoints} \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Toolchain, inventory, and axiom audit.}
The release uses Lean~4.36.0, Lake~5.0.0-src, and Mathlib~\id{v4.36.0}.
The file \id{lakefile.toml} sets \id{autoImplicit = false} and \id{warningAsError = true}.
The 34 modules include the axiom audit and total 3{,}945 lines.
They contain 401 named declarations (212 theorems, 158 definitions, 20 abbreviations, 5 structures, 5 inductives, and 1 typeclass instance).
Mathlib is the only external import.
The SHA-256 digest below covers the SHA-256 listing of \id{ThresholdLowerBounds/*.lean} in C locale order, followed by \id{lean-toolchain}, \id{lakefile.toml}, and \id{lake-manifest.json}.
\[
  \texttt{d6f4473b02bb0aeed7c6f1773d559c7fc1f2f6941639aa68abfb57e798999f68}.
\]
Source scans and inspection confirm zero occurrences of \id{sorry}, \id{admit}, custom \id{axiom}, \id{native\_decide}, \id{unsafe}, \id{implemented\_by}, \id{extern}, \id{partial}, \id{opaque}, \id{meta}, or custom elaborators/macros.
Running \id{\#print axioms} across all 50 headline declarations in \id{VerifyAxioms.lean} reports exclusively \id{[propext, Classical.choice, Quot.sound]}; across all 401 named declarations, 337 depend on all three standard axioms, 44 depend on none, 16 on \id{propext} alone, and 4 on \id{propext} and \id{Quot.sound}.
(As an executable sanity check, evaluating both \id{evaluate} and independent Horner arithmetic at $s = m = 3$ agreed bit-for-bit on all $8^3 = 512$ triples $(x, u, v)$ modulo $X^3 + X^2 + 1$.)

\paragraph{Kernel replay, AI-assisted provenance, and assurance boundary.}
As disclosed in Section~\ref{sec:results}, the proofs, Lean~4 formalization, and manuscript were developed via heavily AI-assisted exploration under human direction, with independent adversarial audits of the definitions, theorem statements, and external prose arguments across multiple model families and machines.
In addition to a clean from-source build (\id{lake build ThresholdLowerBounds}, exit~0 with no warnings) on macOS arm64 and an independent clean from-scratch build on Linux matching the same SHA-256 snapshot digest, every one of the 34 modules was individually elaborated using \id{lean} \id{-DwarningAsError=true} \id{-DautoImplicit=false} and replayed in its own process with \id{LEAN\_NUM\_THREADS=1} and \id{leanchecker -\/-verbose ThresholdLowerBounds.\allowbreak<Module>} (all 34 exited~0).
We note transparently that multi-threaded batch invocation of \id{leanchecker} on Lean~4.36.0 hit a \id{SIGSEGV} (\id{EXC\_BAD\_ACCESS}) inside \id{Lean.\allowbreak importModulesCore} concurrently with \id{Lean.\allowbreak Environment.\allowbreak freeRegions} and \texttt{\_\_munmap} on macOS arm64; the diagnostic showed no kernel rejection or type error, indicating a mapped-region lifetime issue in batch mode rather than a proof failure.
Per-module replay rechecks every module's constants through Lean's kernel against its imported environments; replaying all of Mathlib from an empty environment or via an independent third-party checker would be a distinct assurance claim.

Finally, four auxiliary modules---\id{ResidualCount.lean} (universal padded residual syntax counting), \id{Influence.lean} (Russo's identity on product measures), \id{Multiples.lean} (expected count of active multi-input gates), and \id{HigherDepths.lean}---lie outside the import closure of \id{ExplicitP.lean} and \id{Uniform.lean}, and from \id{HyperplaneCount.lean} only the elementary small-subset bound (\id{binomial\_bound}, \id{small\_bound}) is used, not the Sauer--Shelah hyperplane shattering theorem (\id{hyperplane\_count}).
Our fixed-circuit changing-row dictionary bypasses universal residual synthesis and continuous influence arguments entirely.

\paragraph{Release files and verification instructions.}
The full bundle contains the 34 Lean modules and three project files under \id{Lean4/}.
The arXiv source archive carries the same snapshot under \id{anc/}.
The release \id{README.md} gives commands to check the digest, build the library, and replay its proofs.
The Hexagon archive contains only the four typesetting files.
Find these files in the public release directory.
\par\noindent{\footnotesize\url{https://github.com/Zollicoff/public-cs-math-results/tree/main/ExplicitP_Threshold_LowerBounds}}\par

% =============================================================================
\section{Discussion and Open Problems}
\label{sec:open}
% =============================================================================

\subsection{Higher Real Depths (\texorpdfstring{$d \ge 4$}{d >= 4}) and Checked Recurrence Targets}

Our circuit lower bounds cover real depth at most three ($\THR^3$) and majority over three real layers ($\MAJ \circ \THR^3$, containing $\MAJ^4$).
Extending the coupled-lattice method to unrestricted real threshold circuits of depth $d \ge 4$ ($\THR^d$) remains open.

As an arithmetic guide, \id{HigherDepths.lean} formalizes the rational recurrence starting from $(C_0, Y_0) = (0, 1)$ with $C_{i+1} = C_i + \frac{3}{2} Y_i$ and $Y_{i+1} = 1 + C_i + \frac{1}{2} Y_i$.
It checks $C_i + Y_i = 2^{i+1} - 1$, the closed form $Y_i = \frac{4 \cdot 2^i + (-1/2)^i}{5}$, the slack inequalities $0 \le C_i < 2 Y_i$, $1 \le Y_i \le 1 + C_i$, and $C_i < Y_{i+1}$, and the predicted exponent pairs $(1 + 1/Y_i,\, 2/Y_i)$ for wire power and logarithmic denominator after $i = d - 2$ restriction rounds:
\begin{center}
\vspace{-4pt}
\small
\begin{tabular}{@{}l c l@{}}
\toprule
Target real depth $d$ ($i = d-2$) & Arithmetic pair $(1 + 1/Y_i,\; 2/Y_i)$ & Status in this paper \\
\midrule
$d = 3$ ($i = 1$) & $(5/3,\; 4/3)$ & Proved and verified (Theorem~\ref{thm:main}) \\
$d = 4$ ($i = 2$) & $(17/13,\; 8/13)$ & Arithmetic target only (open) \\
$d = 5$ ($i = 3$) & $(59/51,\; 16/51)$ & Arithmetic target only (open) \\
$d = 6$ ($i = 4$) & $(221/205,\; 32/205)$ & Arithmetic target only (open) \\
\bottomrule
\end{tabular}
\vspace{-4pt}
\end{center}
Converting the $i \ge 2$ rows into circuit lower bounds requires a multi-round restriction induction not proved or formalized here: tracking surviving group sizes and losses across rounds, charging multi-input erasure in \emph{incidences} (\id{Multiples.lean} bounds only expected gate counts), folding constants and literals under shared fan-out and skips, and controlling both current incoming wires and original outgoing multiplicities before the final step.

\subsection{Uniform Average-Case for Votes and Stronger Error Decay}

In Theorem~\ref{thm:finite-vote}, exact agreement on the face $\face$ lets us substitute $\sgn(\mathrm{coded}_{\mathrm{enc}}(x, \omega))$ for $\sgn(v(\mathrm{out}(Z(\omega))))$ inside the discriminator inequality~\eqref{eq:margin}.
When an integer vote $v$ errs on a constant fraction of inputs, its signed margin $\sgn(v(z))(\mathrm{offset}(v) + \mathrm{lin}_v(z))$ can reach $2S + 1$ in the wrong direction on error points, blocking a direct substitution.
Theorem~\ref{thm:uniform}(a) already implies inverse-polynomial uniform advantage at strictly smaller wire budgets (for instance, $O(n^{-1/6}\log^2 n)$ at $w \le n^{4/3}$), whereas proving a uniform average-case wire lower bound for $\MAJ^4$ at the $n^{3/2}/\polylog(n)$ scale, raising the uniform $\THR^3$ wire scale from $n^{3/2}/\log^2 n$ toward $n^{5/3}$, or achieving inverse-polynomial advantage at the full $w = \Theta(n^{3/2}/\log^2 n)$ scale remain open.

\subsection{Operational Cost Mechanization and Concrete Constants}

Two further refinements would strengthen the formal and quantitative guarantees without changing the core proof: formalizing a costed multitape Turing machine interpreter (including input serialization, tape storage, and block-index search) in Lean~4 so that Theorem~\ref{thm:tm-bitcost} sits inside the Lean kernel, and optimizing the block ratios and slack factors to sharpen $2^{-48}$, $2^{-44}$, and the crossover threshold $N_0 = 2^{107}\cdot 784$.

\section*{Disclosure of AI assistance}
This work relied extensively on AI assistance under human direction.
AI tools---including OpenAI's GPT-6.3~Astra, Google's Gemini~4~Neon, and Anthropic's Claude (Fable~5.2, independent verification audit)---assisted with mathematical exploration, proof discovery, parameter tuning, Lean~4 formalization, adversarial review, and manuscript drafting and revision.
Section~\ref{sec:lean} describes the machine checks and identifies the arguments established in prose.
The authors take responsibility for the content.

\clearpage
\bibliographystyle{plainnat}
\bibliography{references}

\begin{thebibliography}{32}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Alman et~al.(2016)Alman, Chan, and Williams]{ACW16}
Josh Alman, Timothy~M. Chan, and Ryan Williams.
\newblock Polynomial representations of threshold functions and algorithmic
  applications.
\newblock In \emph{Proceedings of the 57th Annual IEEE Symposium on Foundations
  of Computer Science (FOCS 2016)}, pages 467--476, 2016.
\newblock \doi{10.1109/FOCS.2016.57}.

\bibitem[Alon et~al.(1992)Alon, Goldreich, H{\aa}stad, and Peralta]{AGHP92}
Noga Alon, Oded Goldreich, Johan H{\aa}stad, and Ren{\'e} Peralta.
\newblock Simple constructions of almost $k$-wise independent random variables.
\newblock \emph{Random Structures \& Algorithms}, 3\penalty0 (3):\penalty0
  289--304, 1992.
\newblock \doi{10.1002/rsa.3240030308}.

\bibitem[Chen and Tell(2019)]{CT19}
Lijie Chen and Roei Tell.
\newblock Bootstrapping results for threshold circuits ``just beyond'' known
  lower bounds.
\newblock In \emph{Proceedings of the 51st Annual ACM SIGACT Symposium on
  Theory of Computing (STOC 2019)}, pages 34--41, 2019.
\newblock \doi{10.1145/3313276.3316333}.
\newblock Also available as ECCC Report TR18-199.

\bibitem[Chen et~al.(2026)Chen, Tal, and Wang]{CTW26}
Lijie Chen, Avishay Tal, and Yichuan Wang.
\newblock Superquadratic lower bounds for depth-2 linear threshold circuits.
\newblock In \emph{Proceedings of the 58th Annual ACM Symposium on Theory of
  Computing (STOC 2026)}, pages 874--885, 2026.
\newblock \doi{10.1145/3798129.3800802}.
\newblock Also available as ECCC Report TR26-039.

\bibitem[Chen et~al.(2018)Chen, Santhanam, and Srinivasan]{CSS18}
Ruiwen Chen, Rahul Santhanam, and Srikanth Srinivasan.
\newblock Average-case lower bounds and satisfiability algorithms for small
  threshold circuits.
\newblock \emph{Theory of Computing}, 14\penalty0 (9):\penalty0 1--55, 2018.
\newblock \doi{10.4086/toc.2018.v014a009}.
\newblock Preliminary version in CCC 2016.

\bibitem[{CSLib Frontier Contributors}(2026)]{CSLibFrontier}
{CSLib Frontier Contributors}.
\newblock \texttt{cslib-frontier}: Computer science formalized in {Lean~4}.
\newblock \url{https://github.com/cslib-community/cslib-frontier}, 2026.
\newblock Repository snapshot \texttt{89bae39e} (accessed December 17, 2026);
  includes \texttt{Discriminator.lean}, \texttt{SmallBias.lean}, and
  \texttt{GoldenRatioParity.lean}.

\bibitem[Goldmann et~al.(1992)Goldmann, H{\aa}stad, and Razborov]{GHR92}
Mikael Goldmann, Johan H{\aa}stad, and Alexander Razborov.
\newblock Majority gates vs.\ general weighted threshold gates.
\newblock \emph{Computational Complexity}, 2\penalty0 (4):\penalty0 277--300,
  1992.
\newblock \doi{10.1007/BF01200426}.

\bibitem[Gr{\"o}ger and Tur{\'a}n(1993)]{GT93}
Hans~Dietmar Gr{\"o}ger and Gy{\"o}rgy Tur{\'a}n.
\newblock A linear lower bound for the size of threshold circuits.
\newblock \emph{Bulletin of the European Association for Theoretical Computer
  Science (EATCS)}, 50:\penalty0 220--222, 1993.

\bibitem[Hajnal et~al.(1993)Hajnal, Maass, Pudl{\'a}k, Szegedy, and
  Tur{\'a}n]{HMPST93}
Andr{\'a}s Hajnal, Wolfgang Maass, Pavel Pudl{\'a}k, M{\'a}ri{\'o} Szegedy, and
  Gy{\"o}rgy Tur{\'a}n.
\newblock Threshold circuits of bounded depth.
\newblock \emph{Journal of Computer and System Sciences}, 46\penalty0
  (2):\penalty0 129--154, 1993.
\newblock \doi{10.1016/0022-0000(93)90001-D}.

\bibitem[Hansen and Podolskii(2010)]{HP10}
Kristoffer~Arnsfelt Hansen and Vladimir~V. Podolskii.
\newblock Exact threshold circuits.
\newblock In \emph{Proceedings of the 25th Annual IEEE Conference on
  Computational Complexity (CCC 2010)}, pages 270--279, 2010.
\newblock \doi{10.1109/CCC.2010.33}.

\bibitem[H{\aa}stad and Goldmann(1991)]{HG91}
Johan H{\aa}stad and Mikael Goldmann.
\newblock On the power of small-depth threshold circuits.
\newblock \emph{Computational Complexity}, 1\penalty0 (2):\penalty0 113--129,
  1991.
\newblock \doi{10.1007/BF01272517}.

\bibitem[Hatami et~al.(2022)Hatami, Hoza, Tal, and Tell]{HHTT21}
Pooya Hatami, William~M. Hoza, Avishay Tal, and Roei Tell.
\newblock Fooling constant-depth threshold circuits (extended abstract).
\newblock In \emph{Proceedings of the 62nd Annual IEEE Symposium on Foundations
  of Computer Science (FOCS 2021)}, pages 104--115, 2022.
\newblock \doi{10.1109/FOCS52979.2021.00019}.
\newblock Proceedings published February 2022; full version in ECCC Report
  TR21-002.

\bibitem[Hatami et~al.(2023)Hatami, Hoza, Tal, and Tell]{HHTT23}
Pooya Hatami, William~M. Hoza, Avishay Tal, and Roei Tell.
\newblock Depth-$d$ threshold circuits vs.\ depth-$(d+1)$ {AND}--{OR} trees.
\newblock In \emph{Proceedings of the 55th Annual ACM Symposium on Theory of
  Computing (STOC 2023)}, pages 895--904, 2023.
\newblock \doi{10.1145/3564246.3585216}.
\newblock Full version in ECCC Report TR22-087 (original Theorem~1.2 / rev.~1
  Theorem~1.1).

\bibitem[H{\"o}rner(2026)]{Hoerner26IPS}
Alexej H{\"o}rner.
\newblock Wire lower bound for parity in bounded-depth threshold circuits.
\newblock \texttt{cslib-frontier} ({Lean~4} module
  \texttt{ImpagliazzoPaturiSaks/Parity.lean}), December 2026.
\newblock Snapshot \texttt{89bae39e} (commit \texttt{6be98aa6}, December 13,
  2026).

\bibitem[Impagliazzo et~al.(1997)Impagliazzo, Paturi, and Saks]{IPS97}
Russell Impagliazzo, Ramamohan Paturi, and Michael~E. Saks.
\newblock Size--depth tradeoffs for threshold circuits.
\newblock \emph{SIAM Journal on Computing}, 26\penalty0 (3):\penalty0 693--707,
  1997.
\newblock \doi{10.1137/S0097539792282965}.

\bibitem[Kabanets et~al.(2017)Kabanets, Kane, and Lu]{KKL17}
Valentine Kabanets, Daniel~M. Kane, and Zhenjian Lu.
\newblock A polynomial restriction lemma with applications.
\newblock In \emph{Proceedings of the 49th Annual ACM SIGACT Symposium on
  Theory of Computing (STOC 2017)}, pages 615--628, 2017.
\newblock \doi{10.1145/3055399.3055470}.

\bibitem[Kane and Williams(2016)]{KW16}
Daniel~M. Kane and Ryan Williams.
\newblock Super-linear gate and super-quadratic wire lower bounds for depth-two
  and depth-three threshold circuits.
\newblock In \emph{Proceedings of the 48th Annual ACM Symposium on Theory of
  Computing (STOC 2016)}, pages 633--643, 2016.
\newblock \doi{10.1145/2897518.2897636}.
\newblock Full version arXiv:1511.07860v1.

\bibitem[Maass(1997)]{Maass97}
Wolfgang Maass.
\newblock Networks of spiking neurons: The third generation of neural network
  models.
\newblock \emph{Neural Networks}, 10\penalty0 (9):\penalty0 1659--1671, 1997.
\newblock \doi{10.1016/S0893-6080(97)00011-7}.

\bibitem[Nag(2026)]{Nag26}
Dev Nag.
\newblock Almost-everywhere near-cubic wire lower bounds for {$\mathrm{SYM}
  \circ \mathrm{THR}$} and {$\mathrm{THR} \circ \mathrm{THR}$}.
\newblock Technical Report TR26-167, Electronic Colloquium on Computational
  Complexity (ECCC), 2026.
\newblock September 6, rev.~1 September 25, 2026; separate Zenodo v3 (October
  16, 2026).

\bibitem[Paturi and Saks(1994)]{PS94}
Ramamohan Paturi and Michael~E. Saks.
\newblock Approximating threshold circuits by rational functions.
\newblock \emph{Information and Computation}, 112\penalty0 (2):\penalty0
  257--272, 1994.
\newblock \doi{10.1006/inco.1994.1059}.

\bibitem[Reitwie{\ss}ner(2026{\natexlab{a}})]{Reitwiessner26}
Christian Reitwie{\ss}ner.
\newblock Improved bounds for depth-two threshold circuits computing
  {Andreev}'s function.
\newblock Technical Report TR26-330, Electronic Colloquium on Computational
  Complexity (ECCC), November 2026{\natexlab{a}}.

\bibitem[Reitwie{\ss}ner(2026{\natexlab{b}})]{Reitwiessner26B}
Christian Reitwie{\ss}ner.
\newblock The {Kane--Williams} depth-three function: Gate, wire and correlation
  bounds.
\newblock \texttt{cslib-frontier} ({Lean~4} module
  \texttt{WeightedThreshold/KaneWilliamsB.lean}), November 2026{\natexlab{b}}.
\newblock Snapshot \texttt{89bae39e} (commit \texttt{c324cfbe}, November 9,
  2026).

\bibitem[Roychowdhury et~al.(1994{\natexlab{a}})Roychowdhury, Siu, and
  Orlitsky]{ROS94b}
Vwani Roychowdhury, Kai-Yeung Siu, and Alon Orlitsky.
\newblock Neural models and spectral methods.
\newblock In Vwani Roychowdhury, Kai-Yeung Siu, and Alon Orlitsky, editors,
  \emph{Theoretical Advances in Neural Computation and Learning}, pages 3--36.
  Springer US, 1994{\natexlab{a}}.
\newblock \doi{10.1007/978-1-4615-2696-4_1}.

\bibitem[Roychowdhury et~al.(1994{\natexlab{b}})Roychowdhury, Orlitsky, and
  Siu]{ROS94a}
Vwani~P. Roychowdhury, Alon Orlitsky, and Kai-Yeung Siu.
\newblock Lower bounds on threshold and related circuits via communication
  complexity.
\newblock \emph{IEEE Transactions on Information Theory}, 40\penalty0
  (2):\penalty0 467--474, 1994{\natexlab{b}}.
\newblock \doi{10.1109/18.312169}.

\bibitem[Sauermann and Xu(2025)]{SX25}
Lisa Sauermann and Zixuan Xu.
\newblock Improved lower bound for hypercube edge slicing.
\newblock arXiv:2510.16592 [math.CO], October 2025.

\bibitem[Tamaki(2016)]{Tamaki16}
Suguru Tamaki.
\newblock A satisfiability algorithm for depth two circuits with a
  sub-quadratic number of symmetric and threshold gates.
\newblock Technical Report TR16-100, Electronic Colloquium on Computational
  Complexity (ECCC), 2016.

\bibitem[Tell(2018)]{Tell18}
Roei Tell.
\newblock Quantified derandomization of linear threshold circuits.
\newblock In \emph{Proceedings of the 50th Annual ACM SIGACT Symposium on
  Theory of Computing (STOC 2018)}, pages 855--865, 2018.
\newblock \doi{10.1145/3188745.3188822}.

\bibitem[Vardi et~al.(2021)Vardi, Reichman, Pitassi, and Shamir]{VRPS21}
Gal Vardi, Daniel Reichman, Toniann Pitassi, and Ohad Shamir.
\newblock Size and depth separation in approximating benign functions with
  neural networks.
\newblock In \emph{Proceedings of the 34th Conference on Learning Theory (COLT
  2021)}, volume 134 of \emph{Proceedings of Machine Learning Research}, pages
  4195--4223, 2021.

\bibitem[Wang and Zhang(2026)]{WZ26}
Yufei Wang and Zhihua Zhang.
\newblock Hypercube edge slicing: An $n^{1-o(1)}$ lower bound.
\newblock arXiv:2612.20555v1 [cs.DM], December 2026.
\newblock Preprint v1, December 13, 2026.

\bibitem[Xie(2026{\natexlab{a}})]{Xie26}
Xinyuan Xie.
\newblock Slicing the hypercube requires $n^{1-o(1)}$ hyperplanes.
\newblock arXiv:2612.14138v2 [math.CO], December 2026{\natexlab{a}}.
\newblock Preprint v2, December 10, 2026.

\bibitem[Xie(2026{\natexlab{b}})]{YXie26Parity}
Ying Xie.
\newblock The wire complexity of approximating parity with constant-depth
  threshold circuits.
\newblock Zenodo preprint, version 1, December 2026{\natexlab{b}}.
\newblock December 15, 2026.

\bibitem[Zhou and Li(2026)]{ZL26}
Hanchao Zhou and Jialei Li.
\newblock {ScaleShift}: Base-two wire lower bounds for threshold circuits.
\newblock arXiv:2612.00239v3 [cs.AI], December 2026.
\newblock Preprint v3, December 14, 2026.

\end{thebibliography}

\end{document}